\documentclass[10pt,letterpaper]{article}

\usepackage[english]{babel}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{subcaption}
\usepackage{enumitem}
\usepackage{epigraph}

\usepackage[redgreen,separate,notoc,sectionnumbering,sharedcounters,tocdepth=2,cleveref]{research}

\setlist[enumerate]{
    label=\textup{(\alph*)},
    leftmargin=*,
    itemsep=0.25em plus 0.1em minus 0.05em, 
    parsep=0pt,
    topsep=0.25em,
    partopsep=0pt
}

\setlist[description]{
  font=\normalfont\bfseries, 
  leftmargin=0pt,            
  labelsep=0.5em,            
  itemsep=0pt,               
  parsep=0pt                 
}

\title{Expressiveness, Verifiability, Tractability: On Computation at Scale}
\author{Benjamin Kaminsky}
\date{\today}
\paperemail{benkaminskymath@gmail.com}
\papermsc{Primary 68N15; Secondary 68Q55, 68N20, 68Q60, 68Q17.}
\paperkeywords{EVT Hypothesis, programming languages, compositionality, proof engineering, metaprogramming}
\paperabstract{What must a programmer, a compiler, or a machine keep track of as a computational system acquires new ways of composing its parts? The Expressiveness, Verifiability, Tractability (EVT) Hypothesis concerns the cost of preserving sufficient descriptions across expressive transitions and the possible incompatibility of requirements that can be met in pairs. We compute the optimal description length in a finite symbolic model and develop an order-theoretic comparison of language designs. We distinguish three modes of failure at the conjectured boundary, concerning correctness, compilability, and comprehensibility. We examine how a language can preserve a sound and predictable checking procedure while requiring its users to master an increasingly elaborate language of proofs and annotations. We then compare Typed Racket and MetaOCaml, distinguishing guarantees about a particular expansion from guarantees about a family of generated programs. Examples from physical computation motivate a broader investigation of how evidence and resource bounds compose. The general Hypothesis remains open.}

\begin{document}
\makepaperfront
\tableofcontents
\clearpage

\section{Introduction}

\epigraph{\textit{``\textsl{\textsc{Iswim}} can be looked on as an attempt to deliver \textsl{\textsc{Lisp}} from its eponymous commitment to lists, its reputation for hand-to-mouth storage allocation, the hardware-dependent flavor of its pedagogy, its heavy bracketing, and its compromises with tradition...''}}{\textnormal{--- Peter Landin, \textit{The Next 700 Programming Languages} (1966) \cite[p.~160]{Landin1966Next700}}}

What are the physical limits of how computational processes can behave? Can we make the \emph{perfect} programming language?

\medskip

Programming languages are often introduced as notational conveniences for describing the same underlying class of computable functions. That perspective is correct but incomplete. In practice, languages differ sharply in \emph{runtime behavior}: evaluation strategy, control flow, resource usage, effect discipline, and the kinds of invariants that can be expressed (or enforced) compositionally. These differences are not cosmetic. They determine what programmers can feasibly build, what compilers can safely optimize, and what properties can be verified without collapsing into undecidable or intractable reasoning.

\medskip

Three long-running research programs frame this paper.

\paragraph{Expressiveness via macros}
Landin’s program is a canonical starting point: rather than treating languages as a zoo of ad hoc syntactic devices, he pushes toward a small set of semantic primitives that generate families of languages with principled behavior. Later, Felleisen makes the informal folklore of “language $A$ is more expressive than language $B$” precise by giving a notion of expressiveness grounded in definability/translation criteria \cite{Felleisen1991ExpressivePower}. This line naturally connects to the semantics tradition in which observable program behavior is characterized operationally and compared to denotational models; in particular, full abstraction and game semantics give a mature account of when a semantic model captures exactly what programs can observe about one another \cite{Abramsky2000FullAbstractionPCF}. Meanwhile, the study of effects and control reveals that small changes in expressive mechanisms (e.g., delimited continuations) can radically alter what can be encoded modularly, and what program transformations remain valid \cite{Dybvig2007MonadicDelimited}.

\paragraph{Verifiability via types}
In parallel, type systems provide a spectrum of partial “static truth”: from practical polymorphism and principled inference \cite{Milner1978Polymorphism}, through foundational dependent type theories in which propositions are types and programs are proofs \cite{CoquandHuet1988CoC}, to modern synthesized accounts that connect these ideas back to everyday language design \cite{Pierce2002TAPL}. Yet types do not magically eliminate limits: they relocate them. Strengthening a system to express richer properties tends to increase proof burden, complicate inference, or require more sophisticated metatheory.

\paragraph{Tractability via understanding}
The third axis is \emph{tractability}: the end-to-end feasibility of using a language as a human tool. Unlike expressiveness (rooted in semantic comparisons and eliminability) and verifiability (rooted in type-theoretic proof disciplines and soundness theorems), tractability is not usually packaged as a single canonical research program in programming languages. Classical complexity theory focuses on the hardness of \emph{decision problems}, whereas our concern is the cost profile induced by a language and its tooling: elaboration/compilation, evaluation, and verification, together with structural proxies for human control. A nearby foundational tradition is \emph{implicit computational complexity}, which designs languages and type disciplines that guarantee resource bounds (often polytime) by construction \cite{DalLago2022ICCsurvey}; at the other extreme, \emph{cost semantics} and resource-aware analyses make evaluation cost explicit and compositional, enabling machine-checkable accounting of runtime behavior \cite{DannerLicataRamyaa2015CostSemantics, HoffmannAehligHofmann2012RAML}.
In this paper, we adopt tractability in a weaker but more general sense: not ``all programs run fast,'' but rather that the language-induced overhead of elaboration, evaluation, and verification remains controllably bounded relative to explicit input and reference-computation costs, and that the resulting control/proof structure remains amenable to local reasoning.

\medskip

\paragraph{The question}
This paper is about the joint boundary of these programs: the tension between \emph{expressiveness} (what behaviors and abstractions a language can represent), \emph{verifiability} (what semantic and safety properties can be checked or proved with usable effort), and \emph{tractability} (what remains computationally and socially feasible at scale). We use the acronym \textsc{EVT} for these constraints. The Hypothesis has two components: the descriptive cost of maintaining compositional sufficiency across expressive transitions, and the structural incompatibility of independently specified expressive, verification, and resource requirements. When a library serves thousands of clients, which obligations can the library author discharge once and which must each user discharge separately?

\medskip

At a high level, the paper develops a framework for making \textsc{EVT} tradeoffs explicit and comparable across languages, and it identifies failure modes for hypothetical ``maximal'' languages that attempt to optimize all axes simultaneously. Concretely:
\begin{itemize}[leftmargin=2.2em]
  \item We give a finite symbolic specialization of compositional sufficiency and its optimal descriptive cost, and relate it to established abstract interpretation.
  \item We formalize a working notion of expressiveness and verifiability sufficient to compare languages beyond “they compute the same functions,” building on established translation- and observation-based approaches introduced above.
  \item We isolate a small set of structural constraints (correctness, compilability, and comprehensibility) and examine identifiable ways these can fail when expressive and verification requirements are pursued together (the \textsc{EVT} failure trichotomy).
  \item We relate the resulting boundary to classical undecidability and to the practical realities of type systems and proof engineering.
  \item We compare the approaches of Typed Racket and MetaOCaml to the construction and verification of programs, and examine related questions in physical computation.
\end{itemize}

\paragraph{A motivating analogy: CAP}
A useful inspiration comes from distributed systems rather than programming language theory: the CAP theorem. In its standard form, CAP states that in the presence of network partitions, a distributed system cannot simultaneously guarantee strong \emph{consistency} and \emph{availability}; one must be weakened when partitions occur \cite{GilbertLynch2002CAP}. Although CAP is about fault-tolerance in a particular physical model (asynchrony and partitions), its rhetorical lesson generalizes: some desirable properties form an \emph{incompatible triple} once one includes a realistic adversary (here, partitions) and demands nontrivial guarantees. We use CAP only as an analogy---not as a technical reduction---to motivate the stance of this paper: language design also lives under hard incompatibilities once one demands (a) rich behavioral expressiveness, (b) strong, usable verification principles, and (c) tractable evaluation and reasoning. The \textsc{EVT} framework can be read as a ``CAP-like'' tradeoff for languages: not the same theorem, but a similar claim that the limits are structural rather than merely historical or aesthetic.

\paragraph{An earlier expressiveness--tractability tradeoff}
An important antecedent to the present Hypothesis is the work of Levesque and Brachman on expressiveness and tractability in knowledge representation and automated reasoning \cite{LevesqueBrachman1987}. Originally developed by Levesque
in 1984, their investigation established that increasing the expressive power of a representational language can dramatically increase the computational difficulty of reasoning within it. The present work does not claim originality for this fundamental observation. Rather, the EVT Hypothesis seeks to examine its
broader implications for programming languages and physical systems of computation, distinguishing the expressive capacities of a substrate from the semantic properties that admit algorithmic verification and the resources required to obtain such guarantees. In particular, EVT considers not only the computational cost of reasoning, but also the limits imposed by correctness,
compilability, and human comprehensibility. We therefore regard the expressiveness--tractability tradeoff of Levesque and Brachman as an important precursor to, rather than a formulation of, the more general Hypothesis advanced here.
\section{Expressiveness, Verifiability, Tractability}

\subsection{The EVT Hypothesis}

The EVT Hypothesis concerns structural constraints on computation, independently of its particular physical realization. We investigate both components here through symbolic computation and programming-language design.

\begin{conjecture}[Expressiveness/Verifiability/Tractability (``EVT'') Hypothesis]\label{EVT}
The conjecture formally comprises two parts:
\begin{enumerate}[label=(\Alph*)]
    \item \textbf{Expressive Transitions and Structural Closure.} The expressive power of a physical computational system is governed by the algebraic, geometric, dynamical, and topological structures through which its processes are realized and composed. We conjecture that there are physically meaningful families of expressive transitions across which economical, compositionally sufficient descriptions of physical behavior cannot be uniformly maintained under fixed observational and resource requirements. In such families the preservation of global verifiability demands new descriptive structure or increasing resources, rather than merely a change of coordinates.

    \item \textbf{Expressiveness/Verifiability/Tractability Trilemma.} For computational systems with specified operational semantics, the simultaneous pursuit of \emph{expressiveness} (geometric or semantic generality), \emph{verifiability} (algebraic checkability or formal assurance), and \emph{tractability} (algorithmic or computational efficiency) is conjectured to encounter structural obstructions to joint attainability.

\emph{\textbf{Requirements on expressiveness, verifiability, and tractability that can be realized in pairs may nevertheless be structurally incompatible when imposed simultaneously.}} The conjecture is a research hypothesis about independently designated classes of designs and requirements: within each proposed specialization, no admissible design satisfies all three requirements, even though each pair can be satisfied. Its mathematical content depends upon the admissible computational operations, verification requirements, and resource constraints of the system.
\end{enumerate}
\end{conjecture}

The two parts ask complementary questions. Part~(A) concerns the minimum resources necessary for a compositionally sufficient description; Part~(B) concerns jointly incompatible requirements on computational designs. Descriptive cost may contribute to a trilemma obstruction, but neither part follows from the other in general. Gauge theory provides a natural physical setting for Part~(A), where the passage from abelian to non-abelian transport can necessitate richer descriptions of compositional behavior~\cite{Kaminsky2026Geocomp}. Section~\ref{sec:symbolic-closure} gives a finite symbolic specialization of Part~(A).

\paragraph{Order-theoretic reading of the trilemma}
Fix a comparison class $\mathcal{S}$ and independently specified requirements $e_*,v_*,t_*$ on its expressive, verification, and resource profiles. Write
\[
\begin{aligned}
\mathcal{S}_E&=\{S\in\mathcal{S}: S\text{ meets }e_*\},\\
\mathcal{S}_V&=\{S\in\mathcal{S}: S\text{ meets }v_*\},\\
\mathcal{S}_T&=\{S\in\mathcal{S}: S\text{ meets }t_*\}.
\end{aligned}
\]
The conjectured obstruction in a specified comparison is
\[
\mathcal{S}_E\cap\mathcal{S}_V\cap\mathcal{S}_T=\varnothing,
\qquad
\mathcal{S}_i\cap\mathcal{S}_j\ne\varnothing
\quad(i\ne j;\ i,j\in\{E,V,T\}).
\]
The requirements may be order bounds or concrete structural guarantees; they need not be numerical thresholds. Pairwise attainability distinguishes a genuinely three-way obstruction from an already incompatible pair. The requirements and comparison class must be fixed independently of the predicted obstruction, and a jointly admissible design would refute that specialization. The existence of a Pareto boundary alone does not establish the conjecture. Neither does a single known obstruction establish a general law. The broad trilemma is a research hypothesis, with each proposed specialization predicting the displayed conditions for its independently designated class and requirements; no universal quantification over all computational systems is asserted. We seek the structural mechanisms that exclude a jointly attainable region, not a universal scalar conservation law.

\subsection{Expressiveness}
\label{sec:expressiveness}

What is ``expressive power''? 

\medskip

If we only ask which \emph{partial computable functions} a language can represent in the usual unbounded idealization, many general-purpose languages collapse into the same equivalence class: they are universal. But programmers do not experience languages as mere function algebras. They experience \emph{abstraction mechanisms}: binding forms, modules, control operators, effects, type disciplines, and the accompanying equational laws and reasoning principles. Expressiveness, in the sense relevant to language design, is about which abstractions can be provided \emph{as primitives} versus which can be treated as \emph{definitional} (``syntactic sugar'') without disturbing the semantic fabric of the language.

\medskip

The modern starting point for making this precise is Felleisen's program: compare languages not by the set of computable functions, but by the existence (or non-existence) of \emph{structure-preserving eliminations} of proposed features. Informally, an extension is ``inessential'' if it can be compiled away by a local, syntax-directed translation that preserves the observable behavior of programs. This section sets up a framework that makes our \emph{micro-} vs.\ \emph{macro-} expressiveness distinction precise and robust enough to support later arguments about \textsc{EVT} tradeoffs.

\medskip

Fix a \emph{language universe} $\mathcal{L}$: a set of term-formers (constructors) together with a notion of \emph{program} and an operational semantics. Concretely, one may think of $\mathcal{L}$ as a grammar of expressions $e$ built from a signature $\Sigma_{\mathcal{L}}$ together with:
\begin{itemize}[leftmargin=2.2em]
  \item a subset $\mathrm{Prog}(\mathcal{L})$ of \emph{closed} expressions designated as programs;
  \item a reduction relation $\to_{\mathcal{L}}$ (small-step) and/or an evaluation judgment $e \Downarrow_{\mathcal{L}} v$ (big-step);
  \item a set of observable outcomes $\mathrm{Obs}$ (e.g.\ termination with a value, raising an exception, producing an I/O trace, divergence).
\end{itemize}
A \emph{sublanguage} $L \preceq \mathcal{L}$ is obtained by restricting $\Sigma_{\mathcal{L}}$ to a subsignature $\Sigma_L \subseteq \Sigma_{\mathcal{L}}$ and inheriting the induced semantics on those terms.

\begin{definition}[Conservative restriction/extension]
\label{def:conservative}
Let $L \preceq \mathcal{L}$ be a sublanguage. A further restriction $L_0 \preceq L$ is a \emph{conservative restriction} if every $L_0$-program has the same observable behavior when evaluated in $L_0$ as when evaluated in $L$ (i.e.\ the added constructs of $L$ do not change the meaning of programs that do not use them). Dually, $L$ is a \emph{conservative extension} of $L_0$ when $L_0 \preceq L$ and $L_0$ is a conservative restriction of $L$.
\end{definition}

Conservativity is the minimum sanity condition needed to discuss whether ``new'' constructs add expressiveness: we do not want an extension to count as ``more expressive'' merely because it changes the semantics of the old language. To compare programs, we need a notion of observability. The most common choice is contextual observation: two terms are equivalent if no program context can tell them apart.

\begin{definition}[Program contexts and contextual equivalence]
\label{def:contextual-equivalence}
A \emph{program context} $C[\cdot]$ for a language $L$ is an $L$-expression with a single hole such that, whenever $e$ is an $L$-expression of the appropriate syntactic category, $C[e]$ is an $L$-program.
We write $\mathrm{Ctx}(L)$ for the set of program contexts of $L$.

Fix an observation function $\mathrm{Obs}_L : \mathrm{Prog}(L) \to \mathrm{Obs}$ (e.g.\ $\mathrm{Obs}$ could distinguish termination-with-value from divergence, or could record traces).
Two $L$-expressions $e,e'$ are \emph{contextually equivalent}, written $e \approx_L e'$, if
\[
\forall C[\cdot]\in \mathrm{Ctx}(L),\quad \mathrm{Obs}_L(C[e]) = \mathrm{Obs}_L(C[e']).
\]
\end{definition}

Note that
\begin{itemize}[leftmargin=2.2em]
  \item The choice of $\mathrm{Obs}$ matters (may-termination vs.\ must-termination, trace equivalence, etc.). For the \textsc{EVT} story, we only need that $\approx_L$ is a congruence induced by contexts, and that it matches the intended notion of ``same behavior'' for the paper's examples.
  \item If one prefers, $\approx_L$ can be defined using a labeled transition system and trace sets; the development below still goes through.
\end{itemize}

\paragraph{Eliminability and translations} We now formalize what it means for an extension to be ``just sugar.'' The key is to restrict the set of admissible translations. Let $L = L_0 + \{F_i\}_{i\in I}$ be a conservative extension of $L_0$ inside some universe $\mathcal{L}$, where the $F_i$ are the \emph{additional} constructors (facilities) not present in $L_0$.

\begin{definition}[Eliminating translation]
\label{def:eliminating-translation}
An \emph{eliminating translation} from $L$ to $L_0$ is an effective function
\[
\phi : \mathrm{Expr}(L) \to \mathrm{Expr}(L_0)
\]
satisfying the following conditions.
\begin{enumerate}[label=(E\arabic*), leftmargin=3.2em]
  \item \textbf{Homomorphism on base constructors.} $\phi$ is homomorphic for all constructors of $L_0$ (equivalently: it commutes with the formation rules of $L_0$), and on variables it acts as identity.
  \item \textbf{Program preservation.} If $P \in \mathrm{Prog}(L)$ then $\phi(P)\in \mathrm{Prog}(L_0)$.
  \item \textbf{Semantic preservation (adequacy).} For all programs $P\in \mathrm{Prog}(L)$,
  \[
  \mathrm{Obs}_L(P) = \mathrm{Obs}_{L_0}(\phi(P)).
  \]
\end{enumerate}
If such a $\phi$ exists, we say that the additional facilities $\{F_i\}_{i\in I}$ are \emph{eliminable} (or \emph{expressible}) in $L_0$ (with respect to $L$).
\end{definition}

This notion permits nonlocal choices in translating the added facilities, but still requires the base constructors to be preserved homomorphically. A general semantics-preserving compiler need not meet that condition.

\paragraph{Macro-eliminability (structure-preserving eliminations)}
Felleisen's key refinement is to capture the Landin intuition of \emph{local} eliminations: translations that remove constructs \emph{compositionally}, without inspecting whole-program structure. This matches how programmers and implementers actually treat ``inessential'' language features: they compile away by macro-expansion or fixed desugaring schemas.

\begin{definition}[Syntactic abstractions]
\label{def:syntactic-abstraction}
A (multi-hole) \emph{syntactic abstraction} over $L_0$ is a context-like term former
\[
A(\cdot_1,\ldots,\cdot_k)
\]
built from the constructors of $L_0$ with $k$ holes, such that plugging in $k$ expressions of the right categories yields an $L_0$-expression.
\end{definition}

\begin{definition}[Macro-eliminability/macro-expressibility]
\label{def:macro-eliminability}
Let $L = L_0 + \{F_i\}_{i\in I}$ be a conservative extension. The added facilities are \emph{macro-eliminable} if there exists an eliminating translation $\phi : L \to L_0$ such that, for each $a$-ary constructor $F \in \{F_i\}_{i\in I}$, there is a fixed $a$-ary syntactic abstraction $A_F$ over $L_0$ with
\[
\phi\bigl(F(e_1,\ldots,e_a)\bigr) \;=\; A_F\bigl(\phi(e_1),\ldots,\phi(e_a)\bigr)
\quad\text{for all } e_1,\ldots,e_a.
\]
In this case we also say: \emph{$L_0$ can macro-express the facilities $\{F_i\}$ (with respect to $L$)}.
\end{definition}

Intuitively: each new construct $F$ has a \emph{single} expansion schema $A_F$ that expresses it using only $L_0$-constructs, and the translation of a compound phrase is obtained by composing the translations of its subphrases.

\paragraph{Micro- vs.\ macro-expressiveness} The micro/macro distinction can now be aligned to the above. Our term \emph{macro-expression} denotes a gain that resists local elimination. In Felleisen's terminology, \emph{macro-expressibility} instead denotes the availability of the elimination itself. The two uses of ``macro'' should not be conflated.

\begin{definition}[Micro-expression (inessential extension)]
\label{def:micro-expression}
A conservative extension $L = L_0 + \{F_i\}_{i\in I}$ is \emph{micro-expressive} (relative to $L_0$, within $\mathcal{L}$) if the added facilities are macro-eliminable in the sense of \cref{def:macro-eliminability}. Equivalently: the extension admits a structure-preserving, local desugaring into $L_0$ that preserves program observations.
\end{definition}

\begin{definition}[Macro-expression (essential extension)]
\label{def:macro-expression}
A conservative extension $L = L_0 + \{F_i\}_{i\in I}$ is \emph{macro-expressive} (relative to $L_0$, within $\mathcal{L}$) if the added facilities are \emph{not} macro-eliminable; i.e.\ there is no joint family of fixed expansion schemas satisfying the elimination conditions for all the added facilities. Binding and substitution are understood hygienically, with the relevant syntactic categories respected.
\end{definition}

Without restricting translations, almost any feature can be simulated by a sufficiently global compilation strategy (CPS conversion, whole-program defunctionalization, staging, proof-carrying code, etc.). Macro-eliminability is a principled way to prevent the comparison from collapsing, by requiring eliminations to be \emph{local} and \emph{structure-preserving}. This makes expressiveness claims reflect what language users typically mean: whether a feature can be provided as mere notation and library code without changing the underlying reasoning principles.

\paragraph{Examples and non-examples}
The following examples calibrate the definitions. They are illustrative; later sections will pick a stable ``reference universe'' tailored to the EVT argument.

\begin{example}[A canonical micro-expressive extension: \texttt{let}]
In a call-by-value $\lambda$-calculus with functions, a \texttt{let}-binding is macro-eliminable by the standard desugaring
\[
\phi(\texttt{let } x = v \texttt{ in } e) \;=\; (\lambda x.\phi(e))\,\phi(v),
\]
with $\phi$ otherwise homomorphic. This is exactly Landin's paradigm of ``inessential'' constructs: a local compilation rule that preserves behavior.
\end{example}

\begin{example}[A canonical ``global'' translation: CPS is not a macro translation]
Continuation-passing style conversion provides a semantics-preserving translation from direct style into a continuation language, and conversely (under hypotheses) an inverse mapping. But CPS is a \emph{whole-program} restructuring: it changes the shape of essentially every subterm, threads an extra continuation argument throughout, and typically requires global administrative reductions. Sabry and Felleisen's analysis of CPS reasoning highlights exactly this phenomenon: CPS-equivalent programs admit reasoning principles that are not available in the original direct-style calculus without additional axioms \cite{SabryFelleisen1993CPS}. In our terminology, CPS exemplifies a global semantics-preserving encoding, not necessarily an eliminating translation in our restricted sense. Its existence does not by itself prove failure of macro-eliminability.
\end{example}

The distinction is relative to the observation model and admissible translations; it is not an absolute classification of programming constructs. In particular, a global encoding need not satisfy the homomorphism condition of \cref{def:eliminating-translation}. Failure of macro-elimination and failure of contextual equivalence preservation are different phenomena. A new facility may invalidate an old reasoning principle, or leave it intact. The relevant question for EVT is which distinctions a sufficient semantic description must preserve, and at what cost. We return to this question in \cref{sec:symbolic-closure}.

\paragraph{Relative expressiveness as a preorder}
Fix a common comparison universe, observation conventions, and a class of admissible syntax-directed translations that contains identities and is closed under composition (including the required treatment of binding and interfaces). These assumptions are part of the model; not every choice of local elimination rules automatically has this closure property.
\begin{definition}[Relative (macro-)expressiveness]
\label{def:relative-expressiveness}
Write $L_0\preceq_{\mathrm{macro}} L_1$ if an admissible translation of $L_0$ into $L_1$ preserves the designated observations. For nested conservative languages the local elimination test above provides one important instance. The comparison is relative to the specified translation class and observation model.
\end{definition}
\begin{proposition}\label{prop:preorder}
$\preceq_{\mathrm{macro}}$ is a preorder.
\end{proposition}
\begin{proof}
Identities witness reflexivity. If $L_0\to L_1$ and $L_1\to L_2$ are admissible, their composite is admissible and preserves observations, witnessing transitivity.
\end{proof}
The order does not assert that every newly added feature is essential, nor that every ordinary compiler qualifies. Micro-expressive extensions may preserve semantic laws under the designated translations; macro-expressive extensions may invalidate or refine existing laws when new contexts distinguish formerly equivalent programs. These distinctions motivate the EVT inquiry, without implying a cost increase in every case.

\subsection{Verifiability}
\label{sec:verifiability}

What is \emph{verifiability}? 

\medskip

Informally, it is the extent to which a language admits \emph{effective, scalable methods} for establishing semantic properties of programs \emph{before} they run. This includes safety properties (``does not go wrong''), representation invariants, effect-discipline claims (``no mutation occurs here''), and richer functional correctness assertions. The \textsc{EVT} perspective treats verifiability as a first-class design axis: languages are not just devices for \emph{expressing} computations, but also for \emph{proving} facts about those computations.

\medskip

A first obstacle is that most interesting semantic properties of programs are not decidable in full generality. Thus, verifiability in practice almost always proceeds by (a) restricting the property language, (b) restricting the program language, or (c) accepting incomplete methods (semi-decision procedures, bounded model checking, interactive proofs, etc.). Type systems are the canonical instance of option (a): they provide a compositional, syntax-directed proof discipline whose judgments can usually be checked mechanically and locally. Pierce’s presentation of type systems is particularly useful here because it isolates what we need for the EVT: a clean separation between \emph{static semantics} (judgments and proofs) and \emph{dynamic semantics} (evaluation), linked by a \emph{soundness theorem}.

\medskip

To speak precisely, we model verification as a relation between programs and specifications.

\begin{definition}[Specifications and satisfaction]
Fix a language $L$ with programs $\mathrm{Prog}(L)$ and an observation map $\mathrm{Obs}_L : \mathrm{Prog}(L)\to \mathrm{Obs}$ (as in \cref{def:contextual-equivalence}). A \emph{specification} is an element $\varphi$ of some specification class $\Phi$ equipped with a satisfaction relation
\[
P \models_L \varphi.
\]
For example, $\varphi$ may assert safety (no stuck states), termination, trace constraints, noninterference, or refinement of an abstract model.
\end{definition}

\begin{definition}[Verifier, soundness, completeness]
A (mechanical) \emph{verifier} for $(L,\Phi)$ is a partial procedure
\[
\mathcal{V} : \mathrm{Prog}(L)\times \Phi \rightharpoonup \{\mathsf{yes},\mathsf{no}\}.
\]
It is \emph{sound} if whenever $\mathcal{V}(P,\varphi)=\mathsf{yes}$, we have $P\models_L \varphi$.
It is \emph{complete} if whenever $P\models_L \varphi$, we have $\mathcal{V}(P,\varphi)=\mathsf{yes}$.
\end{definition}

In realistic settings, completeness is often too strong: we may settle for semi-decision procedures, or for soundness with false negatives, or for a proof-producing verifier that may require user guidance.

\paragraph{Types as lightweight program logics} Type systems instantiate verification by letting \emph{types} themselves play the role of specifications. In the standard account (Pierce), a type system consists of a typing relation $\Gamma \vdash e : \tau$ together with an operational semantics for evaluation. The intended reading is:
\[
\Gamma \vdash e : \tau
\quad\Rightarrow\quad
\text{``under assumptions $\Gamma$, $e$ behaves like a $\tau$-thing.''}
\]
What ``behaves like'' means depends on the semantics and the chosen notion of observation, but the central guarantee is \emph{type safety}.

\begin{definition}[Type safety via progress and preservation (schema)]
Let $L$ be a language with expressions $e$, values $v$, and evaluation step $e\to e'$.
A type system for $L$ is \emph{type safe} if it satisfies:
\begin{enumerate}[label=(TS\arabic*), leftmargin=3.2em]
  \item \textbf{Preservation.} If $\Gamma \vdash e:\tau$ and $e\to e'$, then $\Gamma \vdash e':\tau$.
  \item \textbf{Progress.} If $\varnothing \vdash e:\tau$ (closed well-typed term), then either $e$ is a value or there exists $e'$ with $e\to e'$.
\end{enumerate}
\end{definition}

This is the familiar Wright--Felleisen/Pierce pattern: well-typed programs do not get stuck, and evaluation preserves typing \cite{WrightFelleisen1994TypeSoundness}. In EVT terms, the typing judgment is a proof object (often implicit) that certifies a semantic property (``will not go wrong'').

\medskip

Crucially, types are \emph{compositional} verifiers: judgments are derived by syntax-directed rules that mirror language structure. This compositionality is one of the primary reasons type systems scale: local proofs compose into global guarantees.

\paragraph{The verifiability spectrum: from inference to proof engineering} The \emph{verifiability axis} is not binary. It ranges from fully automatic, low-friction verification to rich, proof-oriented systems with significant human effort. The tradeoff is familiar: the stronger the properties we want to express, the harder it becomes to infer, check, or construct proofs automatically.

\paragraph{Automatic regimes}
At one end sit type disciplines designed for decidable checking and (often) decidable inference: e.g.\ Hindley--Milner style polymorphism and its descendants. The engineering aim is that the verifier is essentially invisible: a compiler elaborates implicit proofs and checks them cheaply.

\paragraph{Expressive regimes}
Moving outward, richer type systems allow richer invariants: polymorphism with higher-rank types, refinement-like constraints, linearity/effects, etc. These systems often preserve decidable \emph{checking} but lose decidable \emph{inference}, shifting work from the machine to the programmer (annotations, proofs, solver hints).

\paragraph{Proof-carrying regimes}
At the far end are dependent type theories, where types may quantify over values and encode full specifications. Coquand and Huet’s Calculus of Constructions is a canonical foundation: it unifies higher-order functions with a powerful dependent type discipline, enabling the Curry--Howard ``programs as proofs'' reading to become an engineering tool. Here, the verifier is a type checker for proofs, but the proof objects may be large, and their construction may require substantial human guidance (tactics, automation frameworks, libraries). One can keep checking decidable by careful design (definitional equality via normalization), while accepting that \emph{finding} proofs or inferring types is generally not algorithmically trivial.

\medskip

\paragraph{The verifiability spectrum}
Fix a common class of encoded verification instances $x=(P,\varphi)$, with truth set $A=\{x:P\models_L\varphi\}$. Three different requirements must be distinguished:
\begin{enumerate}[label=(V\arabic*), leftmargin=3.2em]
  \item \textbf{Decision.} A total procedure accepts exactly the members of $A$.
  \item \textbf{Certification.} A total checker $R(x,\pi)$ accepts only valid certificates: $R(x,\pi)\Rightarrow x\in A$. Certificate completeness is the additional requirement $x\in A\Rightarrow\exists\pi\,R(x,\pi)$.
  \item \textbf{Automatic synthesis.} A procedure constructs accepted certificates from $x$, with a separately specified coverage requirement and resource bound.
\end{enumerate}
The three requirements are not interchangeable. A sound certificate checker may have decidable checking but undecidable proof existence; conversely, a total automatic verifier may remain sound by declining to certify some true claims. The coverage of such a verifier is its accepted subset of $A$. A specification language's ability to state a claim is not a guarantee that it can certify that claim. We compare verification profiles only on shared tasks, with the soundness, coverage, automation, and trusted assumptions made explicit; costs are accounted for under tractability.

\paragraph{Type-based verifiability}
Hindley--Milner inference, explicitly annotated higher-rank types, refinement systems and dependent type theories illustrate different combinations of these requirements. An expressive proof language may permit sophisticated statements while retaining a small decidable checker. Proof construction or inference can nevertheless be expensive or incomplete. The relevant distinction is not whether a language possesses types, but what its judgments guarantee and how those judgments are established.

\begin{definition}[Type-based verifiability (EVT working notion)]
\label{def:type-verifiability}
A type discipline is type-verifiable relative to a designated interpretation of its judgments if purported finite typing derivations can be checked by a total algorithm and accepted closed judgments imply their designated semantic specifications. This condition does not require decidable inference or completeness for an external specification class.
\end{definition}

Type safety, as above, is one possible specification. Stronger forms of assurance require additional semantic theorems, not merely a more elaborate syntax for types.

\subsection{Tractability}
\label{sec:tractability}

What does it mean for a language, semantics, or verification pipeline to be \emph{tractable}?

\medskip

Unlike expressiveness and verifiability, ``tractability'' is not usually treated as a single unified research program in programming languages. Complexity theory, as traditionally formulated, studies the intrinsic difficulty of \emph{decision problems} (e.g.\ $\mathbf{P}$ vs.\ $\mathbf{NP}$), whereas our interest is broader: the \emph{end-to-end cost} of using a language as a human tool.
In particular, a language can be Turing-complete (hence able to express computations of arbitrarily large intrinsic runtime) while still being tractable in the sense that the \emph{overhead induced by the language and its verification discipline} remains controlled.

\medskip

There \emph{is} a nearby line of work worth flagging: \emph{implicit computational complexity} (ICC) studies how language restrictions and typing/logic disciplines can \emph{guarantee} resource bounds on definable computations in specified models. That program is relevant to the EVT as an extreme point: it achieves strong tractability by deliberately sacrificing expressiveness. Our tractability axis is weaker and more pragmatic: it measures whether the \emph{meta-processes} of elaboration, evaluation, and verification are feasible, and whether their costs are stable under realistic programming practice.

\paragraph{Tractability as pipeline cost}

We model the use of a language as a pipeline:
\[
\text{surface program} \;\Rightarrow\text{elaboration,}{\ \ } \;
\text{core program} \;\Rightarrow\text{evaluation,}{\ \ } \;
\text{observable behavior},
\]
optionally accompanied by a proof/certificate that is checked by a verifier.
To avoid baking in a particular compiler or typechecker, we define tractability relative to an explicit choice of (a) an elaboration system, (b) a costed operational semantics, and (c) a certificate checker.

\begin{definition}[Program size]
Fix an encoding of programs as finite strings. For a program $P$, write $|P|$ for its length. Alternative size measures must be compared explicitly; sharing and encoding choices may affect asymptotic bounds.
\end{definition}

\paragraph{Elaboration cost}
Let $L_{\mathsf{surf}}$ be a surface language and $L_{\mathsf{core}}$ a conservative core calculus (often smaller, closer to evaluation).
Elaboration includes macro-expansion, desugaring, and compilation into core.

\begin{definition}[Elaboration system with cost]
\label{def:elab-cost}
An \emph{elaboration system} is a (partial) relation
\[
P \;\Downarrow^{c_{\mathsf{elab}}}\; Q
\]
where $P\in \mathrm{Prog}(L_{\mathsf{surf}})$, $Q\in \mathrm{Prog}(L_{\mathsf{core}})$, and $c_{\mathsf{elab}}\in \mathbb{N}$ is an elaboration cost.
We write $\mathrm{Elab}(P)=Q$ when the witness cost is irrelevant.
\end{definition}

Intuition: macro systems that allow small $P$ to expand into exponentially large $Q$ are \emph{elaboration-intractable} in the sense relevant to the EVT, even though they may increase expressiveness.

\paragraph{Evaluation cost}
To speak about evaluation cost in a semantics-driven way, we use a cost semantics: a big-step relation decorated with a natural-number cost, or an equivalent small-step machine with step-count. (This is standard in the cost-semantics and resource-analysis literature.)

\begin{definition}[Costed evaluation]
\label{def:eval-cost}
A \emph{costed operational semantics} for $L_{\mathsf{core}}$ is a relation
\[
Q \;\Downarrow^{c_{\mathsf{eval}}}\; v
\]
where $Q\in \mathrm{Prog}(L_{\mathsf{core}})$, $v$ is a value (or outcome), and $c_{\mathsf{eval}}\in \mathbb{N}$ measures evaluation cost (e.g.\ number of abstract-machine steps).
\end{definition}

\paragraph{Verification cost}
Verifiability (previous section) says that certain semantic claims can be certified by checkable artifacts.
Tractability asks: are those artifacts and their checks \emph{feasible}?

\begin{definition}[Certificates and checking cost]
\label{def:cert-cost}
Fix a specification class $\Phi$ (often induced by a type system) and a notion of certificate $\pi$.
A \emph{certificate checker} is a total procedure
\[
\mathrm{Check}(P,\varphi,\pi)\in \{\mathsf{yes},\mathsf{no}\}
\]
such that $\mathrm{Check}(P,\varphi,\pi)=\mathsf{yes}$ implies $P\models\varphi$ (soundness).
We write $c_{\mathsf{chk}}(P,\varphi,\pi)$ for the cost of running $\mathrm{Check}$ and $|\pi|$ for the size of the certificate.
\end{definition}

This schema covers:
\begin{itemize}[leftmargin=2.2em]
\item ordinary typechecking (certificate implicit; $\pi$ is a derivation tree),
\item proof-carrying code and certified resource bounds \cite{CraryWeirich2000RBC},
\item proof terms in dependent type theories (certificate explicit; checking is typically decidable, but proof construction may be expensive).
\end{itemize}

\paragraph{The EVT notion: polynomial overhead, not polynomial runtime}

A key design choice: we do \emph{not} define tractability as ``all programs run in polynomial time.'' That would collapse tractability into ICC (and would make most general-purpose languages ``intractable'' by definition). Instead, we measure whether the \emph{language-induced overhead} is polynomially bounded relative to the designated input sizes and reference computation.

\begin{definition}[Pipeline cost]
\label{def:pipeline-cost}
Given an elaboration system and costed evaluation as above, define the total pipeline cost for a terminating $P$ by
\[
c_{\mathsf{pipe}}(P)
\;=\;
c_{\mathsf{elab}}(P) \;+\; c_{\mathsf{eval}}(\mathrm{Elab}(P)).
\]
If verification is included for a target specification $\varphi$ with certificate $\pi$, define the verified pipeline cost by
\[
c_{\mathsf{pipe}}^{\mathsf{ver}}(P,\varphi,\pi)
\;=\;
c_{\mathsf{elab}}(P)\;+\;c_{\mathsf{chk}}(P,\varphi,\pi)\;+\;c_{\mathsf{eval}}(\mathrm{Elab}(P)),
\]
and the verified artifact size by $|P|+|\varphi|+|\pi|+|\mathrm{Elab}(P)|$.
\end{definition}

\begin{definition}[Polynomial overhead tractability]
\label{def:poly-overhead-tractable}
Fix a representation, a class of inputs, an implementation, and a reference cost for executing the same task. Polynomial overhead is a resource requirement on specified stages of the pipeline. For instance:
\begin{enumerate}[label=(T\arabic*), leftmargin=3.2em]
\item Elaboration halts on every designated input $P$, accepting or rejecting within $p(|P|)$ steps; accepted output has size at most $p(|P|)$.
\item Checking halts on all triples $(P,\varphi,\pi)$ within $p(|P|+|\varphi|+|\pi|)$ steps, including rejection. A separate certificate-size requirement, if demanded, bounds the size of some accepted certificate for each positive instance in the designated coverage class by $p(|P|+|\varphi|)$.
\item Where automatic synthesis is required, its time, output size, and coverage are independently specified. For evaluation, an overhead bound may take the form $p(|P|+|x|+c_{\rm ref}(P,x))$ on designated terminating tasks with input $x$ and reference execution cost $c_{\rm ref}$. Semantic preservation, including the treatment of divergence, is a separate requirement.
\end{enumerate}
Here $p$ denotes a polynomial in the indicated fixed encoding and cost model; one may use different polynomials for different stages. No absolute polynomial bound on intrinsic program runtime is implied.
\end{definition}

A fast checker is not evidence for short certificates or fast synthesis. Nor is polynomial elaboration implied by a bound on successful compilations alone.

\paragraph{Relation to resource analysis}
Cost semantics and automatic amortized resource analysis provide techniques for compositional accounting of machine resources. A complete EVT comparison must also account for certificate representation (including sharing), proof production, preprocessing, and the trusted base. The cost of constructing a proof must not disappear simply because checking is cheap.

\paragraph{Human tractability}
Derivation size, dependency width and locality of repair remain candidate explanatory variables, not definitions of human understanding. Derivation size depends on representation: a shared DAG may encode a proof much more economically than its unfolded tree. A narrow graph can still require reasoning across a long chain of dependencies. The following proxy should be evaluated against controlled observations of programmers and proof engineers.

\begin{definition}[Cognitive control width (CFG pathwidth proxy)]
\label{def:cognitive-width}
Let $\mathrm{CFG}(P)$ be a control-flow graph for $P$ (or for $\mathrm{Elab}(P)$) in a standard sense.
Define the \emph{cognitive control width} by
\[
\mathrm{CCW}(P) \;=\; \mathrm{pw}(\mathrm{CFG}(P)),
\]
where $\mathrm{pw}(\cdot)$ is graph pathwidth.
Optionally, for proof-carrying regimes, one can analogously define $\mathrm{CCW}_{\mathsf{proof}}(P,\pi)$ using a proof-dependency graph built from the derivation structure.
\end{definition}

Two concrete calibration facts (for context, not as axioms of the EVT):
\begin{itemize}[leftmargin=2.2em]
\item Structured (goto-free) programs have strong sparsity properties in their control-flow graphs; classic work shows bounded treewidth for broad classes of structured programs \cite{Thorup1998TreewidthCFG}.
\item More recently, control-flow graphs of structured programs have been shown to have bounded \emph{pathwidth} as a function of nesting depth, together with efficient construction of decompositions \cite{ConradoGoharshadyLam2023PathwidthCFG}.
\end{itemize}

These results motivate width as a candidate proxy. Certain analyses benefit from bounded width, but neither efficient analysis in general nor low human reasoning cost follows from the graph parameter alone.

\paragraph{Human-side motivation}
On the HCI side, Green and Petre's \emph{Cognitive Dimensions of Notations} provides a vocabulary for discussing human tractability (viscosity, visibility, error-proneness, etc.) and explicitly frames usability as a space of tradeoffs rather than a single scalar \cite{GreenPetre1996CogDims}. Width parameters are not a replacement for cognitive dimensions; rather, they are one formal knob that can partially explain why some notations and control structures are easier to manipulate and analyze than others.

\section{Correctness, Compilability, and Comprehensibility}
\label{sec:evt-failures}

We now turn to the failure modes of the EVT Trilemma: not the definitions of the axes, but the ways systems of computation can fail when pushed toward the conjectured boundary. Our strategy is to study \emph{failure modes} obtained by holding specified requirements fixed while pursuing increasingly demanding expressive and verification targets.

Throughout this section, keep in mind the intended meaning of our guardrails:
\begin{itemize}
  \item \textbf{Correctness.} Accepted proofs/certificates correspond to true semantic claims.
  \item \textbf{Compilability.} The elaboration--checking--evaluation pipeline has controlled (e.g.\ polynomial) overhead, as in \cref{sec:tractability}.
  \item \textbf{Comprehensibility.} The system remains usable as a human interface, rather than an opaque proof-search engine.
\end{itemize}
We treat comprehensibility as a distinct (human-facing) constraint even though it partially overlaps with our broader tractability discussion.

\subsection{Girard's Type System}
\label{sec:girard-type-system}

\textbf{Loss of Correctness.}
A \emph{Girard type system} is one whose expressive ambitions come at the \emph{expense of the logical consistency} of its underlying proof calculus.\footnote{The designation refers to a hypothetical failure scenario inspired by Girard's paradox, not to System F or any particular calculus introduced by Girard. In particular, undecidable type inhabitation does not itself imply logical inconsistency.}

\begin{definition}[Girard type system]
\label{def:girard-type-system}
In this scenario, the type system accepts inhabitants as proofs of propositions, including an intended empty type $\bot$, while its unrestricted term-forming or conversion rules permit an inhabitant of $\bot$. The failure is logical inconsistency, not undecidability of proof existence.
\end{definition}

A perfectly consistent proof assistant may encode halting as inhabitation: an inductive proposition asserting that a machine halts can have a finite execution trace as its proof. Checking a trace is decidable although finding one is undecidable in general. Even undecidable typability in Curry-style System F~\cite{Wells1999SystemFUndecidable} does not establish inconsistency. General computation must be admitted as \emph{proof} without appropriate restrictions for the following mechanism to apply.

This is the realm of a language where one can express quickly, compile fast, and understand easily. Only to be met with the situation where they must then remark
\begin{quotation}
\emph{``...hold a second, why did my proof of $1 = 0$ pass typechecking?''}
\end{quotation}
A sound system can instead restrict its proof calculus, distinguish partial computations from proofs, accept incomplete inference, or permit expensive proof search.

\paragraph{Core mechanism of failure}
General computation at the type or term level is not itself inconsistent. The danger lies in extending the trusted interpretation of evidence to computations that need not produce a value, or in admitting conversion or self-reference rules that derive false propositions. A design may instead restrict the proof calculus, isolate partial computations behind an effect discipline, retain an explicit certificate requirement, or relinquish complete automatic inference. The correctness failure is the particular case where those distinctions are abandoned while arbitrary inhabitants are still regarded as proofs.

A canonical way soundness collapses is by admitting \emph{general recursion as proof}.

\begin{proposition}[General recursion trivializes the logic]
\label{prop:general-recursion-trivializes}
Let $\mathcal{T}$ be a Curry--Howard style type system with:
\begin{enumerate}[label=(H\arabic*), leftmargin=3.2em]
  \item an empty type $\bot$ and an elimination principle $\mathsf{exfalso}_A : \bot \to A$ for every type $A$ (principle of explosion), and
  \item a fixed-point operator $\mathsf{fix}_A : (A\to A)\to A$ for every type $A$ (general recursion at the term/proof level).
\end{enumerate}
Then every type $A$ is inhabited (the logic is inconsistent).
\end{proposition}

\begin{proof}
Let $f \triangleq (\lambda x{:}\bot.\ x) : \bot \to \bot$. Define
\[
\mathsf{loop} \triangleq \mathsf{fix}_{\bot}(f) : \bot.
\]
Then for any $A$, define $\mathsf{explode}_A \triangleq \mathsf{exfalso}_A(\mathsf{loop}) : A$.
\end{proof}

\textbf{Coq vs. Idris on type safety.} Proof assistants based on normalization (e.g.\ Coq's CIC) enforce termination/guardedness conditions precisely to prevent \cref{prop:general-recursion-trivializes}. Coq's kernel uses a syntactic guardedness/structural recursion criterion (the ``guard condition'') rather than admitting unrestricted fixed points \cite{Gimenez1995GuardedDefs,Barras2006GuardCondition}. But what if we allow general recursion at the proof level? Imagine we write something like this in a dependently typed language \emph{without} a termination/totality discipline enforced by the kernel (or with it disabled) \cite{Brady2013Idris}:

\begin{verbatim}
loop : False
loop = loop
\end{verbatim}

\noindent
This defines a divergent term of type \texttt{False}, not a valid total proof. Only if the proof discipline accepts such a term as evidence does logical inconsistency follow. In the hypothetical unrestricted setting we can then write:

\begin{verbatim}
explode : a
explode = case loop of {}
\end{verbatim}

\noindent
This is the principle of explosion: from $\bot$ one can produce anything. In other words, once $\bot$ is inhabited, \emph{every} proposition becomes provable, and the proof system collapses.

\paragraph{Formal version: the Curry paradox} The above is one route (general recursion). A second route is \emph{self-reference}. Curry's paradox shows that if a system admits sufficiently strong self-referential propositions of the form
\[
C \;\leftrightarrow\; (C \to F),
\]
then it can derive the arbitrary conclusion $F$ (hence prove everything) \cite{Curry1942Inconsistency,Shapiro2017CurryParadoxSEP}.
One clean way to package this for the EVT is as a schema.

\begin{proposition}[Curry fixed-point schema implies triviality]
\label{prop:curry-schema}
Work in a logic/type theory with implication introduction and elimination, contraction, and both directions of the asserted equivalences available as theorems.
Assume the following \emph{fixed-point schema}:
for every formula/type-valued expression $\varphi(X)$, including the negative occurrence in $X\to F$, there exists a closed formula/type $C$ such that
\[
C \;\leftrightarrow\; \varphi(C).
\]
Then for every closed formula $F$, the logic proves $F$.
\end{proposition}

\begin{proof}
Take $\varphi(X)\triangleq (X\to F)$, so $C \leftrightarrow (C\to F)$.
Assume $C$. The forward implication gives $C\to F$; using the assumption again gives $F$. Discharging the assumption yields $C\to F$. The reverse implication of the fixed-point equivalence then yields $C$, and modus ponens gives $F$. The repeated use of the assumption is the contraction step.
\end{proof}

\paragraph{Type-theoretic analogues}
Collapsing universe stratifications in certain dependent calculi can likewise yield Girard/Hurkens-style paradoxes~\cite{Coquand1986GirardParadox,Hurkens1995GirardSimplification}. Universe hierarchies, guarded recursion and restrictions on trusted reflection are examples of disciplines that prevent particular failures. None implies that expressive proof systems are generally unsound.

\medskip
\noindent\textit{In summary.} The type system eats the language.

\subsection{Tarski's Compiler}
\label{sec:tarski-compiler}

\textbf{Loss of Compilability.}
A \emph{Tarski compiler} is a compiler (more broadly: an elaborator/typechecker pipeline) that is asked to produce \emph{truth inside itself}.

\medskip

The name is deliberate. Tarski’s undefinability phenomenon can be summarized informally as: once a system is expressive enough to encode arithmetic, it cannot contain a truth predicate for its own sentences satisfying the full ``$T$-schema'' without collapse \cite{Tarski1936Truth}. We use this as an analogy---not a literal reduction---for what happens when a language design tries to make the compiler silently discharge arbitrary semantic obligations while remaining both correct and human-friendly.

\paragraph{Compilability as a working constraint}
In the scenario analysis, \emph{compilability} is the requirement that the compilation pipeline is a \emph{total, predictable procedure}: given a program, it should either (a) produce compiled output, or (b) reject with a diagnostic, within controlled resource bounds. When compilation includes elaboration, implicit argument inference, unification, and proof search, compilability becomes a substantive constraint rather than a default expectation.

\begin{definition}[Tarski compiler]
\label{def:tarski-compiler}
Fix a language $L$ whose static discipline expresses a class of propositions/specifications $\Phi$ (often via types).
A compiler pipeline $\mathsf{Comp}$ for $L$ is called a \emph{Tarski compiler} if it is expected to satisfy all three of the following:
\begin{enumerate}[label=(TC\arabic*), leftmargin=3.2em]
  \item \textbf{Correctness.} Whenever $\mathsf{Comp}$ accepts a program, the accepted implicit obligations are semantically valid (soundness of compilation and checking).
  \item \textbf{Comprehensibility.} Programmers may omit large parts of the proof/annotation burden; the system attempts to infer or synthesize missing logical structure ``in the background.''
  \item \textbf{Internal truth production.} For a wide class of implicit obligations $\varphi \in \Phi$, the compiler is expected to \emph{decide} (or effectively settle) whether $\varphi$ holds, as part of determining whether the program compiles.
\end{enumerate}
\end{definition}

The tension is immediate when the obligations are undecidable and full coverage is demanded: (TC3) is then a demand that compilation act like a truth oracle for a rich internal logic, while (TC2) shifts responsibility from the human to the compiler. This is the second failure state, the \emph{Tarski Compiler}. It occurs when one designs a language that is highly expressive ($E$) and insists on consistency (soundness/verifiability), but also tries to remain comprehensible---meaning that ordinary programmers can write code without supplying full formal proofs. The goal is to remain powerful and safe, but still human-friendly; then the price is that the compiler inherits the missing work: elaboration becomes proof search.

\paragraph{Core mechanism of failure} The design typically includes all of the following:
\begin{itemize}
  \item a static logic expressive enough to encode nontrivial propositions (e.g.\ dependent types, rich refinement constraints, higher-order encodings);
  \item a correctness mandate: accepted programs must come with valid certificates (explicit or implicit);
  \item an ergonomic mandate: the user does not write the certificates in full, so the compiler tries to infer/synthesize them.
\end{itemize}

\noindent
As a result, compilation begins to include:
\begin{itemize}
  \item \textbf{Typechecking as theorem proving.} ``Does this elaborate/typecheck?'' becomes ``is there a proof of this obligation?''
  \item \textbf{Inference as proof search.} The compiler runs search procedures (unification, instance resolution, tactic-like automation).
  \item \textbf{Compile-time nontermination/blowup.} These procedures are, in general, not guaranteed to terminate or to remain within predictable bounds.
\end{itemize}

For a sound and complete certificate system with enumerable candidate strings and a total checker, enumeration gives a procedure that eventually accepts every valid instance. On an invalid instance it may search forever. The obstruction arises when we also require a definitive answer on every input in an undecidable class.
A canonical example of a difficult inference problem is \emph{higher-order unification}, which arises during elaboration of dependently typed terms. Unrestricted unification is undecidable already at second order. Higher-order search procedures and their restrictions are consequently important in practice~\cite{Goldfarb1981Unification,Huet1975Unification}.

\begin{proposition}[Automatic synthesis obstruction]
\label{prop:infinite-compiler-structural}
Let $A$ be an undecidable set of encoded verification instances, with a total certificate checker $R(x,\pi)$ such that $x\in A$ if and only if some finite certificate $\pi$ satisfies $R(x,\pi)$. Suppose instances can be effectively supplied to a compiler without the certificates. No compiler can simultaneously be total on these instances, accept only instances in $A$, and accept every instance in $A$ by synthesizing a certificate.
\end{proposition}
\begin{proof}
If such a compiler existed, running it on an instance and inspecting its accept/reject result would decide membership in $A$, contrary to the hypothesis.
\end{proof}
A sound bounded search can always reject unresolved obligations. Such a compiler avoids the failure of compilability at the cost of the demanded automatic coverage. The obstruction concerns this particular completeness requirement, not typechecking or proof assistants as such.

\paragraph{Real-world examples}
This failure mode is the compiler being asked to do the following, on demand:

\begin{quote}
\textit{``Here is a vague, high-level, partially specified statement. Please reconstruct the missing formal proof that makes it valid, and do so while I wait for compilation.''}
\end{quote}

\noindent
Sometimes the proof does not exist. Sometimes it exists but requires a search space so large that compilation becomes effectively unbounded. In the limit, compilation becomes an interactive theorem-proving session that has been hidden behind the \texttt{build} command. This phenomenon is visible whenever automation is made ``too helpful'' in expressive proof-oriented languages:
\begin{itemize}
  \item In Coq, \texttt{auto} and \texttt{eauto} use depth-bounded search. A larger hint database can increase branching, and a valid proof can lie beyond the chosen depth. A programmer can supply an intermediate lemma or direct the search explicitly~\cite[Automation]{CoqTactics}.
  \item In Agda, resolving one instance argument may generate another instance goal of the same form. A search-depth limit converts such a loop into a reported error~\cite{AgdaInstances}.
\end{itemize}

\medskip
\noindent\textit{In summary.} The language eats the compiler.

\subsection{Landin's Revenge}
\label{sec:landins-revenge}

\textbf{Loss of Comprehensibility.} \emph{Landin's Revenge} occurs when the semantic and proof-theoretic demands of a language \emph{exceed the cognitive and practical capacities of its user base.}

\medskip

A natural objection to the EVT is the following. If a type system is powerful enough, why can we not have maximal expressiveness and maximal verifiability simultaneously? Wouldn't paradoxes (Girard-style) or nontermination (Tarski-style) automatically prevent a system from becoming ``too perfect''? Why introduce a third---and seemingly opaque---failure state?

Recall the programmer in \cref{sec:tarski-compiler} who wanted the compiler to reconstruct a missing proof while waiting for a program to compile. Suppose the compiler designer turns the request around.

\begin{quote}
\textit{``Why don't you write the proof? I'll check it for you.''}
\end{quote}

\noindent
The compiler designer has a point. If finding the proof is what gets us into trouble, why not simply require that the programmer supply it? After all, we have already distinguished the problem of \emph{checking} a certificate from that of \emph{constructing} one.

\paragraph{Core mechanism of failure}
Consider the certificate checker $\mathrm{Check}(P,\varphi,\pi)$ of \cref{def:cert-cost}. Suppose the rest of the compilation pipeline meets the bounds of \cref{sec:tractability} and the checker runs in time polynomial in $|P|+|\varphi|+|\pi|$. We can now insist on both
\begin{itemize}
  \item \textbf{Correctness.} The compiler accepts a claimed property of $P$ only upon checking adequate evidence for it.
  \item \textbf{Compilability.} The compiler performs a bounded amount of inference and rejects a program if the remaining obligations have been left unresolved.
\end{itemize}
What have we accomplished? For every obligation left to the user, we have made the question ``How do I prove $\varphi$?'' part of the question ``How do I write $P$?'' In a sufficiently expressive system the \emph{language of certificates}---typing derivations, coercions, proof terms, tactic scripts, etc.---can itself be a fairly sophisticated programming language. Our programmer is now expected to be proficient in both.

\paragraph{Cognitive and structural burden}
One might object that any competent library designer would hide the proofs. Indeed, it would be rather odd to require every user of a sorting routine to prove, on each occasion, that the routine sorts. But suppose that the user supplies the comparison function. Which properties of that function did the library author assume in proving the correctness of the sort? Who establishes that the user's comparison satisfies them?

A programmer who orders records by surname may quite reasonably regard two distinct records as equal \emph{for the purposes of sorting}. If the library requires a proof that equality under comparison implies equality of records, the programmer has been handed a false proposition. One can add a tie-breaking key, change the specification to admit ties, or choose a different library. Which of these is correct depends on what the program was supposed to do. No amount of ingenuity with tactics will settle the matter.

Herein lies the structural difficulty. A decision made in the specification of a library determines what its clients must prove, sometimes several layers of abstraction removed from the decision itself. A single implicit argument can oblige the programmer to understand which instance was selected, which equations it satisfies, and where those equations enter the proof. The size of the resulting proof term tells us very little about what the programmer had to know to supply that argument. The visibility of such dependencies is one of the cognitive dimensions discussed in \cref{sec:tractability}~\cite{GreenPetre1996CogDims}.

\paragraph{Real-world examples}
Quite elementary programs already exhibit aspects of this phenomenon.
\begin{itemize}
  \item In Idris, $0+n=n$ follows immediately by reflexivity, whereas $n+0=n$ for an arbitrary natural number $n$ requires a further argument. Addition is defined by recursion on its first argument~\cite[Proving Theorems]{IdrisTheorems}. Thus a programmer who appends the empty vector to a vector of length $n$ may have to prove a theorem of arithmetic just to recover the original length in the type of the result.
  \item In Haskell, matching a constructor of a generalized algebraic data type can establish a type equality needed to check another pattern. GHC checks the patterns of a function clause from left to right. Exchanging the arguments in the function's signature and definition can therefore turn a perfectly acceptable clause into a type error~\cite{GHCGADTs}. To understand the error one has to know \emph{when} the equality becomes available to the type checker.
\end{itemize}

Neither example by itself presents much difficulty to an experienced user. The question is how much of the metatheory of a language its users must master in order to carry out quite ordinary tasks. Landin sought to free the programmer from the incidental complexities of the underlying machine~\cite{Landin1966Next700}. There is a certain irony in doing so only to require an intimate acquaintance with the internal workings of the compiler.

When we delegate the remaining obligations to the programmer in order to preserve both correctness and compilability, we arrive at the following warning.
\begin{quote}
\emph{If one wants consistency and compilability in a highly expressive verification regime, then one cannot in general hide the semantic difficulty in the compiler. The difficulty reappears as proof burden and annotation burden for the human.}
\end{quote}

To illustrate the third failure state, let us consider the construction of a hypothetically highly expressive and verification-oriented programming language. Introducing \textsc{MAXlang}\texttrademark.

\paragraph{Design slogan}
\textsc{MAXlang} aims to be:
\begin{itemize}
  \item \textbf{Maximally expressive.} Full general recursion, effects, metaprogramming, reflection, the works.
  \item \textbf{Maximally verifiable.} Every exported behavior must come with a machine-checkable certificate.
  \item \textbf{Compiler-friendly.} The kernel only \emph{checks} certificates; it does not perform open-ended proof search.
\end{itemize}
In other words, \textsc{MAXlang} preserves correctness and compilability by making the programmer supply whatever the logic requires.
The result is predictable compilation---at the cost of comprehensibility.

\medskip

\paragraph{A small program in MAXlang} The following program is schematic pseudocode, not a tested implementation; the explicit obligations illustrate the interface rather than constitute a complete formal correctness proof.
Here is ``hello world''---not in the sense of printing a string, but in the sense of performing a mundane task: sorting a list of integers.

\begin{quote}\small
\begin{verbatim}
module Demo.Sort

-- Built-ins (informal): Nat, Int, List, (<=), etc.
-- Dependent subset type {x : A | P x} is written:  Subset A P
-- Proof terms are explicit; rewriting requires explicit equality transport.
-- Termination is required for definitional equality; general recursion exists
-- but must carry an explicit semantic certificate when exported.

-- A predicate that a list is sorted.
Sorted : List Int -> Type
Sorted []            = Unit
Sorted [x]           = Unit
Sorted (x :: y :: t) = (x <= y) × Sorted (y :: t)

-- A predicate that two lists are permutations (multiset equality).
Perm : List Int -> List Int -> Type
Perm xs ys =  (CountEq xs ys)   -- assume standard multiset counting spec

-- The "specification type" for a sorting function:
-- It must return a list that is sorted AND is a permutation of the input.
SortSpec : Type
SortSpec = (xs : List Int) -> { ys : List Int | Sorted ys × Perm xs ys }

-- Now we write insertion sort, but MAXlang requires evidence at each step.
insert : (x : Int) -> (ys : List Int) ->
         { zs : List Int | Sorted ys -> Sorted zs × Perm (x :: ys) zs }
insert x [] =  [x]  with
  proof Sorted[]ToSorted[x]  : Sorted [] -> Sorted [x]
  proof PermInsertNil        : Perm (x :: []) [x]

insert x (y :: t) =
  if x <= y then
    (x :: y :: t) with
      proof SortedInsertFront :
        Sorted (y :: t) -> Sorted (x :: y :: t)
      proof PermInsertFront :
        Perm (x :: (y :: t)) (x :: y :: t)
  else
    let rec = insert x t in
    let zs  = rec.value in
    (y :: zs) with
      proof SortedInsertTail :
        (Sorted (y :: t)) ->
        (Sorted zs) -> (y <= head zs) ->
        Sorted (y :: zs)
      proof PermInsertTail :
        Perm (x :: (y :: t)) (y :: zs)

-- The actual sort function.
sort : SortSpec
sort []       = [] with proof TrivialSortedNil : Sorted []
                     proof TrivialPermNil     : Perm [] []
sort (x :: t) =
  let ih  = sort t in
  let ys  = ih.value in
  let prS = ih.proof.left  in     -- Sorted ys
  let prP = ih.proof.right in     -- Perm t ys
  let ins = insert x ys in
  ins.value with
    proof FinalSorted :
      -- combines prS with the insert proof:
      Sorted (ins.value)
    proof FinalPerm :
      -- combines prP with the insert proof:
      Perm (x :: t) (ins.value)
\end{verbatim}
\end{quote}

There is nothing exotic about sorting. The burdensome part is that \textsc{MAXlang} forces every mundane function to carry:
\begin{itemize}
  \item a \emph{semantic specification} (here: sortedness and permutations),
  \item explicit proof terms (or proof skeletons) for every nontrivial step,
  \item explicit transports/rewrites (hidden above behind the word \texttt{proof}).
\end{itemize}
The aim is a small kernel and predictable compilation, obtained by avoiding open-ended proof search. These properties would still have to be established for the proposed language. But the \emph{surface language} has become a proof engineering environment, even for tasks that normal programmers expect to be one screen of code.

\medskip

\noindent\textit{In summary.} The language eats the programmer.

\begin{table}[htbp]
    \centering
    \caption{Failure modes of the EVT trilemma}
    \label{tab:sl_failure_modes}
    \renewcommand{\arraystretch}{1.5} 
    \begin{tabular}{@{} p{0.20\linewidth} p{0.22\linewidth} p{0.31\linewidth} p{0.18\linewidth} @{}}
        \toprule
        \textbf{Preserved} & \textbf{Broken Constraint} & \textbf{Resulting Pathology} & \textbf{Failure Mode} \\
        \midrule
        
        Correctness \newline 
        Compilability & 
        Comprehensibility & 
        Programmers may need extensive expertise in category theory and modal logic to use the language & 
        Landin's Revenge \\
        
        Correctness \newline 
        Comprehensibility & 
        Compilability & 
        A compiler or interpreter may never halt due to undecidable analyses or infinite proof search & 
        Tarski's Compiler \\
        
        Compilability \newline 
        Comprehensibility & 
        Correctness & 
        A pleasant interface accepts invalid proofs or semantic claims & 
        Girard's Type System \\
        
        \bottomrule
    \end{tabular}
\end{table}

\medskip

These scenarios motivate the conjectured boundary on jointly attainable expressiveness, verifiability, and tractability. Insisting on the relevant expressive and verification requirements can expose logical inconsistency (if soundness is abandoned), algorithmic intractability or undecidability (if complete analysis is demanded), or human incomprehensibility (cognitive overload). Relaxing completeness, automation, or expressiveness can avoid these failure modes; the scenarios are not an exhaustive impossibility theorem for all language designs.

\subsection{Kogge's Return?}
\label{sec:kogges-return}

\textbf{On hardware intolerance and expressivity.}
Even if it could be designed, \textsc{MAXlang} might struggle to run efficiently on commodity hardware in the way ordinary ``general-purpose'' languages do. Why might this be the case?

\medskip

Landin’s remark about delivering \textsc{Lisp} from ``hand-to-mouth storage allocation'' is a clue: the expressive affordances of a language are never purely syntactic. They come with a runtime model (allocation, representation, control, effects), and that runtime model has a \emph{hardware footprint}. Historically, when the footprint was large enough, it motivated building machines around the language.

\paragraph{Hardware intolerance}
We will call a language \emph{hardware-tolerant} if it admits efficient implementations on a stable, commodity execution substrate (a fixed ISA and memory hierarchy), without requiring language-specific microarchitectural support beyond what is already ubiquitous. Conversely, a language is \emph{hardware-intolerant} when its dominant costs are tied to semantic mechanisms that are poorly matched to the commodity substrate, so that acceptable performance requires either (a) extensive dynamic compilation machinery, or (b) specialized hardware support.

This is not meant as a sharp complexity-theoretic classification; it is an engineering distinction. Its purpose in the EVT is to explain why ``maximal'' expressiveness tends to drag the execution platform along with it.

\paragraph{Why the Lisp Machine existed}
The MIT Lisp Machine project is the canonical example of hardware intolerance being treated as a first-class design constraint. The goal was not merely to run \textsc{Lisp} \emph{at all}, but to run it efficiently by moving key semantic mechanisms into the architecture:
tagged representations (data with built-in type fields), microcoded support for high-level operations, and storage-management features such as garbage collection tightly integrated with the machine model \cite{Bawden1977LispMachineProgress, Greenblatt1980LispMachine, Moon1984GCLargeLispSystem}.
The design philosophy is explicit in the literature: Lisp machines are ``high-level language computer architectures,'' where the boundary between ``language runtime'' and ``hardware'' is intentionally blurred \cite{Steele2002EvolutionOfLisp, Weinreb1981LispMachineManual}.

On that reading, Landin’s warning is not aesthetic. It is architectural: certain forms of expressivity (especially those built around pervasive allocation, dynamic representation, and reflective control) create a pressure gradient toward bespoke execution support.

\paragraph{Modern day situation} But excluding computer history museums, retro-hacker conventions, or perhaps the basements of various DARPA/Air Force research labs, one does not find working Lisp machines.\footnote{The rumor that Symbolics Lisp Machines were the main backbone behind the infamous Cold War era ``Star Wars'' program was, in all likelihood, an elaborate hoax perpetrated by early Usenet trolls.} Modern commodity computing largely converged on a small number of ISA families and broadly ``RISC-like'' microarchitectural principles, driven by VLSI design constraints, toolchain/ecosystem lock-in, and economies of scale \cite{PattersonDitzel1980RISC}. Even when contemporary CPUs are not purely RISC in an ISA sense, their performance envelope is dominated by a standardized substrate: pipelines, caches, branch predictors, SIMD, and a memory hierarchy optimized for common workloads. In such an environment, languages that demand unusual runtime services must either simulate them in software (VMs, JITs, GC) or accept large constant factors.

\paragraph{Kogge and the architecture of symbolic computers}
A complementary perspective comes from Peter Kogge’s textbook \emph{The Architecture of Symbolic Computers}, which treats ``symbolic'' execution models (functional and logic language computing, dynamic representations, heap-centric computation, graph reduction, pattern-driven control) as architectural first-class citizens rather than mere software conventions \cite{Kogge1991SymbolicComputers}. Kogge’s central theme aligns with the Lisp Machine lesson: once a language’s semantic core relies heavily on mechanisms such as tagged representations, pervasive allocation, indirect addressing, and runtime-managed structure (including garbage collection), the performance-critical path is no longer ``a fast inner loop'' on a stable instruction set, but a tight interplay between evaluation strategy, memory system behavior, and runtime services. 

In such regimes, the naive von Neumann/RISC abstraction (a fixed ISA executing a uniform stream of instructions over unstructured memory) becomes a poor semantic match. Efficiency pressures naturally reintroduce language-specific support: either in the architecture (tags, specialized primitives, microcode-like support) or in an increasingly elaborate compilation/runtime tower (JITs, staged specialization, and aggressive representation management). This is precisely the sense in which highly expressive symbolic substrates can become \emph{hardware-intolerant}: the more the language shifts computation into rich runtime structure, the more the ``machine'' must effectively internalize that structure to execute it efficiently.

\paragraph{MAXlang pushes the pressure to the limit}
\textsc{MAXlang} is intentionally designed to maximize expressiveness and verifiability. But note what that means operationally:
\begin{itemize}
  \item \emph{Expressiveness} pushes semantic phenomena into the language (reflection, metaprogramming, rich effects, intensional equality, etc.).
  \item \emph{Verifiability} pushes obligations into the static world (proof terms, equality witnesses, termination/totality artifacts, refinement evidence).
\end{itemize}
The combined result is that a ``program'' is no longer merely an instruction stream. It is a coupled object: code \emph{plus} certificates \emph{plus} a meta-level that may compute with those certificates.

At that point, the classical separation between ``compile'' and ``run'' becomes unstable. One principled way to see this is through program specialization: compilation can be viewed as specializing an interpreter (or semantic evaluator) to a fixed source program (Futamura’s perspective) \cite{Futamura1999PartialEvalCompilerCompiler,JonesGomardSestoft1993PEBook}.
When the semantic apparatus is simple, specialization yields a stable target (machine code for a fixed ISA).
When the semantic apparatus includes rich metalevel computation and proof-relevant evaluation, efficient execution increasingly looks like \emph{specializing the evaluator itself} to the particular program’s proof obligations and reflective behavior.
In the speculative limit, one might imagine increasingly program-specific abstract machines. This is a design intuition, not an optimality theorem.

This is the intended architectural reading of ``every program defines its own hardware'': not that literal silicon must be fabricated per program, but that particular workloads may be a poor match for a fixed substrate. Possible responses include:
\begin{itemize}
  \item a tower of staging/JIT/specialization machinery that effectively synthesizes a program-specific execution strategy, or
  \item reconfigurable computing (microcode/FPGA-like specialization), where the ``instruction set'' is itself a residual artifact of compilation.
\end{itemize}
A uniform processor remains possible; proof erasure, specialization and ordinary compilation may recover efficient execution in many cases. The costs of verification and runtime need not fall on the same hardware. Our point is that native realization and simulation can have different resource profiles, and that the universal ``do-what-I-mean'' compiler faces the independent synthesis obstruction of \cref{sec:tarski-compiler}. On the physical side, there are genuine thermodynamic limits on information processing (e.g.\ Landauer’s principle relating logical irreversibility to heat dissipation) \cite{Landauer1961Irreversibility}. We invoke such results only as a reminder that computation is not free: unbounded elaboration, unbounded proof normalization, and unbounded meta-level execution are not merely theoretical inconveniences---they collide with finite time, energy, and memory.

\paragraph{Landin’s warning, updated}
Landin’s gumblings about Lisp’s appetites (allocation discipline, pedagogical heaviness, syntactic and semantic overhead) read today like a warning about the whole ``maximal language'' fantasy. In the \textsc{MAXlang} limit, the appetite is no longer just for heap cells; it is for compilation effort, proof artifacts, and meta-level computation. And in an era of LLM-aided programming, where abstraction layers can be generated faster than they can be understood, the pressure toward hardware-intolerant semantics is stronger rather than weaker.
\section{Expressive Transitions and the Language Design Landscape}
\label{sec:ev-curve}

Part~(A) concerns the cost of maintaining compositionally sufficient descriptions across expressive transitions. We first give a symbolic specialization in which this cost can be calculated exactly. Part~(B) motivates a second, complementary approach: comparison of language designs by expressive facilities, verification guarantees, and resource requirements. We develop the $E/V$ landscape through partial orders and then reintroduce tractability through resource-constrained design spaces. The descriptive-cost example is not itself a lower bound on program verification time or a proof of the trilemma.

\subsection{Compositional Sufficiency in Symbolic Computation}
\label{sec:symbolic-closure}

Let $X$ be a finite nonempty state space, $F$ a family of total operations $X\to X$, and $r:X\to O$ a designated observation. Write $F^*$ for finite words of operations, including the empty word, interpreted by composition. Two states are observationally indistinguishable under admissible composition when
\[
x\sim_F y\quad\Longleftrightarrow\quad r(w(x))=r(w(y))\quad\text{for every }w\in F^*.
\]
This is the state-based counterpart of contextual equivalence in \cref{def:contextual-equivalence}. A description $q:X\to D$ is \emph{compositionally sufficient for the readout} if $q(x)=q(y)$ implies $x\sim_F y$. If updates are also required to act directly on summaries, the kernel of $q$ must be stable under every $f\in F$. The quotient constructed below meets both requirements. In the finite model, the canonical quotient $X/{\sim_F}$ also supports induced operations and readout: for $f\in F$, the implication $x\sim_F y\Rightarrow f(x)\sim_F f(y)$ follows by appending $f$ before any observation word. Thus the quotient is a sufficient compositional state space, not merely a list of isolated observations.

\begin{proposition}[Optimal finite symbolic description]
\label{prop:finite-description}
Measure descriptive cost by the fixed number of binary bits used to store a state summary. Require all states to be represented, and fix $F$ and $r$ independently of the encoding. Then the minimum cost over sufficient descriptions is
\[
K(F,r)=\left\lceil\log_2 |X/{\sim_F}|\right\rceil.
\]
If $F_0\subseteq F_1$ on the same state space and with the same readout, then $K(F_0,r)\le K(F_1,r)$.
\end{proposition}
\begin{proof}
States in different equivalence classes cannot share a description, so at least $|X/{\sim_F}|$ distinct bit strings are required. Encoding the quotient classes attains this bound. The induced operations and readout can be implemented by finite tables. Enlarging $F$ adds observation contexts, so $\sim_{F_1}\subseteq\sim_{F_0}$ and the number of classes cannot decrease.
\end{proof}

\begin{example}[A symbolic structural-closure separation]
\label{ex:register-closure}
Let $X_n=\{0,\ldots,2^n-1\}$ for $n\ge 2$, with readout $r(x)=x\bmod 2$. Initially let $F_0(n)=\{I\}$, where $I(x)=x+1\bmod 2^n$. The parity of $I^k(x)$ is determined by $r(x)$ and $k$, so exactly two observational classes exist. Enlarge the operation set to $F_1(n)=\{I,R\}$ with $R(x)=\lfloor x/2\rfloor$. For $0\le j<n$, the observations $r(R^j(x))$ recover the $j$th binary digit of $x$. Distinct states are therefore distinguishable. By \cref{prop:finite-description},
\[
K(F_0(n),r)=1,\qquad K(F_1(n),r)=n.
\]
Consequently the original family has uniformly bounded descriptive cost while the enlarged family does not. Both have finite sufficient descriptions at every size. The new operation genuinely extends the old operation monoid: powers of $I$ are bijective, whereas $R$ is not.
\end{example}

This is the scaling pattern of Part~(A) of the EVT Hypothesis, proved here for a fixed-width symbolic storage model. The observation task is unchanged; the new contexts demand additional distinctions. The bound concerns the minimum state information over all such summaries, with $n$, the operations and the observation task fixed at each size. It does not count the number of operations, lookup-table size, verification time, or human proof effort. It does not assert that the added operation is macro-expressive in Felleisen's language-theoretic sense: that classification would require a specified syntax and translation discipline. Nor does every expressive enlargement split observational classes. An added operation already compatible with the quotient can preserve the same descriptive cost.

\paragraph{Relation to abstract interpretation}
This mechanism is classical. In abstract interpretation, a concrete transformer $f:C\to C$, abstraction $\alpha:C\to A$, and abstract transformer $f^\sharp:A\to A$ may satisfy the exactness condition
\[
\alpha\circ f=f^\sharp\circ\alpha.
\]
This form of completeness expresses the absence of additional abstraction loss under the transformer, relative to the chosen domain. If the available transformers are enlarged, completeness of the original abstract domain may fail. The literature on complete abstract interpretations studies refinements and restrictions that restore completeness under appropriate hypotheses; strong preservation connects abstract-domain refinement with the observations expressible by a specification language~\cite{GiacobazziRanzatoScozzari2000,RanzatoTapparo2007}. Galois connections provide the order-theoretic infrastructure for many such constructions, but no separate Galois connection between the EVT axes is assumed. Our finite quotient is a particular exact abstraction, not a new general theorem of abstract interpretation. The EVT research question concerns resource growth for the best admissible descriptions across specified families of transitions.

This perspective also extends to quantum programming. Yu and Palsberg's quantum abstract interpretation uses tuples of projections to represent information about quantum states, with abstraction and concretization forming a Galois connection. Their static analysis establishes selected assertions in polynomial time without explicitly simulating the full quantum state~\cite{YuPalsberg2021QuantumAI}. This illustrates the advantage of retaining the distinctions needed for a specified verification task rather than insisting on an exact description of every observable. The abstraction's soundness does not require completeness for arbitrary quantum observations.

\subsection{Order-Theoretic Foundations of Expressiveness and Verifiability}
\label{sec:ev-uncomputable}
\label{sec:ev-orders}

It is tempting to assign numerical functionals $E(L)$ and $V(L)$ directly. There are three logically distinct questions: what these quantities should measure; whether comparisons in the chosen model are algorithmically decidable; and whether scalar coordinates retain the structure of those comparisons. A finite feature inventory can be computed without being a faithful measure of semantic power. Conversely, a well-defined semantic order need not admit an effective decision procedure or a faithful representation in a single real coordinate.

\paragraph{Expressiveness}
In a translation-relative account, the central question is whether an admissible translation exists between languages, subject to preservation of observations, e.g.
\[
\exists\phi\in\mathsf{Trans}(L',L)\quad
\forall P\in\mathrm{Prog}(L'),\qquad
\mathrm{Obs}_{L'}(P)=\mathrm{Obs}_{L}(\phi(P)).
\]
Here the translation class is part of the comparison, rather than the class of arbitrary compilers. Even checking semantic equivalence for particular programs can be undecidable. For example, a proposed translator for a universal language that replaces a designated computation by a fixed divergent program cannot in general be checked for semantic preservation even on that computation: deciding whether the original computation diverges would decide halting. This does not prove that every translation-existence problem is undecidable; particular feature families can admit effective comparisons.

\paragraph{Verifiability}
The ability to state a property, the ability to check supplied evidence, and the ability to decide the property uniformly are different notions. Each admits different kinds of numerical summary. Counting expressible specifications, for example, says little about the set of instances for which a given discipline can construct or check evidence. An effective inventory of verifier rules is not a decision procedure for their semantic coverage. A language may even gain a new verification method without losing any existing expressive facility. The relevant obstructions are relative to a task class and to the demanded notion of verification.

\paragraph{Rice's theorem and the symbolic limiting regime}
\label{sec:rice-genericity}
Finite abstraction refinement is not undecidability. In an acceptable effective numbering of all partial computable functions (with computable universal evaluation and effective specialization), Rice's theorem says that the index set of any nontrivial extensional property of those functions is undecidable~\cite{Rice1953Classes,Rogers1967}. This rules out uniform sound and complete decision on arbitrary indices, not decidable checking of supplied evidence or all useful static guarantees. Reflection and self-interpretation can contribute to the expressive facilities of symbolic languages, but neither is a necessary premise for every loss of semantic sufficiency. Rice supplies a classical limiting obstruction to global classification rather than the mechanism of all EVT tradeoffs.

\paragraph{A concrete obstruction to effective comparison}
Fix an acceptable numbering $\varphi_e$ and the common task universe $\mathcal Q=\{q_i:i\in\mathbb N\}$, where $q_i$ asks whether $\varphi_i(0)$ converges. For each $e$, effectively construct a design with the same universal core and a certificate discipline that accepts only certificates for $q_e$, checking a finite terminating execution trace for that computation. The verification coverage of the design is nonempty exactly when $\varphi_e(0)$ halts. Thus an algorithm deciding whether this coverage is empty uniformly in the encoded design would decide halting. Even a binary score recording that precise coverage property would be noncomputable. By contrast, the number of syntactic features in a specified finite language family is plainly computable. Neither example establishes a universal noncomputability theorem for $E$ or $V$.

The order-theoretic approach below avoids the requirement of a canonical numerical measurement. It makes comparisons explicit before asking whether particular comparisons or numerical presentations are effective.

\paragraph{Language designs and comparative orders}

Fix a comparison universe of languages with designated operational semantics, observations and admissible translations, as in \cref{sec:expressiveness}. We take a language design to include its verification discipline, rather than treating verification as intrinsic to its syntax.

\begin{definition}[Language design]
A design is a pair $\mathbf L=(L,\mathcal T)$, with a language $L$ and a sound checkable discipline $\mathcal T$ in the designated interpretation. Implementations, trusted assumptions and resource models are specified when imposing cost requirements.
\end{definition}

\paragraph{The expressiveness order}
Define
\[
\mathbf L_0\preceq_E\mathbf L_1
\quad\Longleftrightarrow\quad L_0\preceq_{\mathrm{macro}}L_1.
\]
Reflexivity and transitivity follow from \cref{prop:preorder}. The chosen observation and translation discipline determines what counts as a direct realization. A global compiler can preserve computability while failing to preserve the relevant syntactic organization.

\paragraph{The verifiability order}
For comparison, fix a common universe $\mathcal Q$ of semantic verification tasks. Each task includes the designated computation (or semantic object), specification, and interpretation of what it means for that specification to hold. Where languages differ, designate admissible representations of the same task and require their semantic correctness. Mere equivalence of one observed output is not enough to transport an arbitrary specification. Fix also the verification regime (e.g.\ checking supplied evidence, or automatic discharge with specified trusted assumptions). The task set must not change between comparisons.

\begin{definition}[Verifiability preorder]
\label{def:verifiability-preorder}
Let $\mathcal V(\mathbf L)\subseteq\mathcal Q$ consist of tasks for which the design can supply the designated sound guarantee: in the certificate regime, an admissible representation and a finite accepted certificate exist. In an automatic regime, the specified procedure must discharge the task. Define
\[
\mathbf L_0\preceq_V\mathbf L_1
\quad\Longleftrightarrow\quad
\mathcal V(\mathbf L_0)\subseteq\mathcal V(\mathbf L_1).
\]
\end{definition}

Inclusion is reflexive and transitive, including when coverage is empty. Specification expressivity alone is not coverage. This comparison need not be complete, and the two directions need not be comparable. For multiple verification regimes, use a separate coordinate for each (or tasks tagged by regime), so that proof existence cannot substitute for automatic verification.

\paragraph{Resource-sensitive subsumption}
\label{par:verifiability-subsumption}
Coverage does not account for how costly a guarantee is to obtain. For a fixed representation and cost model, one may additionally compare the minimum certificate length, checking cost, and synthesis cost (where required), with failure and unavailable resources recorded explicitly. One possible refinement in the certificate regime is the following. Write $W_i(q)$ for the set of accepted representations and certificates of a task $q$ in design $i$, and $c_i(q,w)$ for their nonnegative encoded size and checking cost (as a designated scalar cost). Fix a common size $|q|$ for tasks. Define polynomial resource subsumption by requiring a nondecreasing polynomial $p$ with
\[
\forall q\in\mathcal Q\ \forall w\in W_0(q)\ \exists w'\in W_1(q):\quad
c_1(q,w')\leq p\bigl(|q|+c_0(q,w)\bigr).
\]
The condition implies coverage inclusion. Identity witnesses and the polynomial $p(t)=t$ establish reflexivity; composing witness choices and their polynomial bounds establishes transitivity (the common task size is unchanged). If effective certificate transport is additionally demanded, its time and trusted assumptions must be included. We use coverage alone for the basic $V$-order and impose independent resource requirements in \cref{sec:ev-frontier}.

\paragraph{Numerical scales as presentations}
If we draw an ``E/V curve'' in $[0,1]^2$, we should treat $E(L)$ and $V(L)$ as \emph{presentations} of these preorders by monotone maps into the unit interval:
\[
E: (\mathrm{Lang},\preceq_E)\to ([0,1],\le),
\qquad
V: (\mathrm{Lang},\preceq_V)\to ([0,1],\le),
\]
chosen for visualization rather than computability.
Nothing in the core argument requires $E$ and $V$ to be computable functions.

A monotone scalar map need not reflect order: if $a$ and $b$ are incomparable, a scalar coordinate either ranks them or identifies them. A faithful single-coordinate embedding is possible only for a total order on the quotient. Finite posets can instead be embedded in a product of Boolean coordinates by recording their principal downsets; $a\leq b$ holds exactly when $\downarrow a\subseteq\downarrow b$. Such an encoding is mathematically faithful but not necessarily an informative empirical measure. We distinguish order preservation from order reflection throughout.

\paragraph{Lambda-calculus as calibration}
\label{sec:endpoints}
To anchor the discussion, we fix two well-studied calibration points: the untyped $\lambda$-calculus (ULC) and the simply typed $\lambda$-calculus (STLC). These are not claims about \emph{all} programming languages; they are calibration points inside the standard semantic universe used throughout PL theory.

\paragraph{Endpoint 1: untyped lambda calculus (ULC)}
The untyped $\lambda$-calculus is the archetypal ``pure expression machine'': it has only abstraction and application. In its standard form, it is computationally universal: it can represent all partial computable functions (under standard encodings of numbers and partial functions) \cite{Church1936, Turing1937, Barendregt1984Lambda}.

Concretely, ULC admits nontermination ubiquitously, e.g.
\[
\Omega \;\triangleq\; (\lambda x.\ x\,x)\ (\lambda x.\ x\,x),
\]
and no static structure in the calculus itself prevents such terms.

As an \textsc{EV} endpoint, ULC motivates the ``high $E$, low $V$'' corner:
\begin{itemize}
  \item \textbf{High expressiveness.} Universality and minimal primitives make it a convenient target for embeddings.
  \item \textbf{Low verifiability.} Without a static discipline, normalization is not guaranteed for all terms, although particular syntactic fragments and external proof systems can supply nontrivial guarantees.
\end{itemize}
In a qualitative chart calibrated to unrestricted application and automatic normalization guarantees, ULC illustrates the high-$E$, low-$V$ direction. Universality alone does not establish a maximum in the translation-relative order.

\paragraph{Endpoint 2: simply typed lambda calculus (STLC)}
The simply typed $\lambda$-calculus adds a static discipline (types and typing rules) that enforces a strong semantic invariant: \emph{well-typed programs do not go wrong}. More strongly, STLC is \emph{strongly normalizing}: every well-typed term terminates \cite{Tait1967SN,Girard1972SN}.

This moves STLC toward the ``high $V$'' corner:
\begin{itemize}
  \item \textbf{High verifiability.} Typechecking is decidable and supports standard progress/preservation soundness theorems (as discussed in \cref{sec:verifiability}).
  \item \textbf{Lower expressiveness.} The calculus is not computationally universal (no general recursion without extensions), so it cannot express all partial computable functions.
\end{itemize}
STLC illustrates the opposite direction on these particular calibration tasks, not zero expressive power or a maximum of verifiability.

\medskip

ULC and STLC demonstrate that within closely related calculi, restricting admissible terms can establish a strong global invariant. The goal of the EVT program is to generalize this observation from these toy calculi to the richer design space of modern languages and verification systems, and to identify the structural constraints that force the boundary.

\subsection{A Programming Language Design Space}
\label{sec:ev-frontier}
\label{sec:design-space-S}

The discussion above treats ``the $E/V$ curve'' as a visual guide. Formally, however, we will \emph{not} attempt to define computable real-valued scores $E(L),V(L)\in[0,1]$ for arbitrary languages. Instead, we model tradeoffs order-theoretically: languages are compared by preorders, and the ``boundary'' is a set of Pareto-maximal designs.

\paragraph{The product preorder and the frontier}
We now combine the two axes into a single preorder.

\begin{definition}[$E/V$ product preorder]
\label{def:ev-product-preorder}
Define
\[
\mathbf{L}_0 \preceq_{EV} \mathbf{L}_1
\quad:\Longleftrightarrow\quad
\mathbf{L}_0 \preceq_E \mathbf{L}_1 \ \text{ and }\ \mathbf{L}_0 \preceq_V \mathbf{L}_1.
\]
Write $\mathbf{L}_0 \prec_{EV} \mathbf{L}_1$ if $\mathbf{L}_0 \preceq_{EV} \mathbf{L}_1$ and not $\mathbf{L}_1 \preceq_{EV} \mathbf{L}_0$.
\end{definition}

\begin{definition}[Pareto-maximal $E/V$ designs]
\label{def:ev-frontier-def}
Let $\mathcal{S}$ be a set of language designs (e.g.\ a family generated from a fixed core by adding features).
The \emph{$E/V$ frontier} of $\mathcal{S}$ is the set
\[
\mathrm{Frontier}_{EV}(\mathcal{S})
\;=\;
\bigl\{\mathbf{L}\in\mathcal{S}\ :\ \nexists\ \mathbf{L}'\in\mathcal{S}\ \text{with}\ \mathbf{L} \prec_{EV} \mathbf{L}'\bigr\}.
\]
\end{definition}

\begin{proposition}[Frontier antichain]
\label{prop:frontier-antichain}
Define $\mathbf L\equiv_{EV}\mathbf L'$ when both $\mathbf L\preceq_{EV}\mathbf L'$ and $\mathbf L'\preceq_{EV}\mathbf L$. The induced order on $\mathcal S/{\equiv_{EV}}$ is a partial order. The images of Pareto-maximal designs form an antichain. If $\mathcal S$ is nonempty and its quotient is finite, the frontier is nonempty.
\end{proposition}
\begin{proof}
Mutual subsumption is an equivalence relation by reflexivity and transitivity; these same properties ensure the quotient order is well-defined, and antisymmetry follows from the quotient. Two distinct comparable maximal classes would give a strict improvement over the smaller one. In a nonempty finite poset, any strict ascending chain terminates at a maximal element.
\end{proof}
A greatest element, if it exists, dominates every element; it is stronger than a maximal element. In that case the quotient frontier is a singleton, not evidence for a tradeoff. Infinite preorders need not have any maximal element (for example, an unbounded ascending chain). No general existence of multiple incomparable maxima follows from these definitions. \Cref{fig:pareto-maxima} contrasts the two possibilities in an illustrative finite design space.

\begin{figure}[htbp]
\centering
\begin{subfigure}[t]{0.47\linewidth}
\centering
\begin{tikzpicture}[x=1.12cm,y=0.95cm,>=Latex, every node/.style={font=\small}]
  \fill[black!7] (0,0) -- (0,3.4) -- (1.0,3.4) -- (1.0,2.7) -- (1.9,2.7) -- (1.9,1.9) -- (2.8,1.9) -- (2.8,1.1) -- (3.7,1.1) -- (3.7,0) -- cycle;
  \draw[->] (0,0) -- (4.05,0) node[right] {$E$};
  \draw[->] (0,0) -- (0,3.95) node[above] {$V$};
  \draw[black!55,thin] (0,3.4) -- (1.0,3.4) -- (1.0,2.7) -- (1.9,2.7) -- (1.9,1.9) -- (2.8,1.9) -- (2.8,1.1) -- (3.7,1.1) -- (3.7,0);
  \foreach \x/\y in {.55/1.2,.8/2.5,1.4/.65,1.65/1.7,2.2/.75,2.5/1.3,3.15/.45} {\fill[black!50] (\x,\y) circle (1.5pt);}
  \foreach \x/\y in {1.0/3.4,1.9/2.7,2.8/1.9,3.7/1.1} {\fill (\x,\y) circle (2.4pt);}
\end{tikzpicture}
\caption{Incomparable maximal designs.}
\end{subfigure}\hfill
\begin{subfigure}[t]{0.47\linewidth}
\centering
\begin{tikzpicture}[x=1.12cm,y=0.95cm,>=Latex, every node/.style={font=\small}]
  \fill[black!7] (0,0) rectangle (3.7,3.4);
  \draw[black!55,thin] (0,3.4) -- (3.7,3.4) -- (3.7,0);
  \draw[->] (0,0) -- (4.05,0) node[right] {$E$};
  \draw[->] (0,0) -- (0,3.95) node[above] {$V$};
  \foreach \x/\y in {.55/1.2,.8/2.5,1.4/.65,1.65/1.7,2.2/.75,2.5/2.9,3.15/1.8,3.4/2.5} {\fill[black!50] (\x,\y) circle (1.5pt);}
  \fill (3.7,3.4) circle (2.4pt);
  \node[anchor=south east,font=\footnotesize] at (3.7,3.48) {Greatest element};
\end{tikzpicture}
\caption{A jointly optimal design.}
\end{subfigure}
\caption{Two schematic finite design spaces with numerical $E/V$ coordinates. Black points are maximal designs; gray points are dominated designs. The shaded regions represent downward-closed attainable requirements in these coordinates, not additional designs. Both spaces have a Pareto frontier, but its existence alone does not establish a structural tradeoff.}
\label{fig:pareto-maxima}
\end{figure}

\paragraph{How the ``curve'' picture survives}
The informal picture of an $E/V$ boundary is best understood as a \emph{visualization} of
$\mathrm{Frontier}_{EV}(\mathcal{S})$ under some chosen monotone coordinates (a ``chart'').
That is, one may map designs to $(x,y)\in[0,1]^2$ by any monotone summaries of $\preceq_E$ and $\preceq_V$ for the sake of exposition. But the invariant object is the frontier in the preorder, not a literal function $V=F(E)$.

\medskip

\noindent
With this in place, ULC and STLC serve as calibration points (extreme corners) inside a chosen family $\mathcal{S}$, as discussed in the calibration paragraphs of \cref{sec:ev-orders}.

\paragraph{Resource-constrained frontiers}
Let $\mathcal S$ be a fixed comparison class and let $c(\mathbf L)$ record the designated cost profile, including required coverage and implementation assumptions as fixed above. For a budget $b$ in a common ordered resource space, put
\[
\mathcal S_b=\{\mathbf L\in\mathcal S:c(\mathbf L)\leq b\},
\qquad \mathcal P_b=\mathrm{Frontier}_{EV}(\mathcal S_b).
\]
The cost may be a vector of bounds rather than a universal scalar. For $b\leq b'$ we have $\mathcal S_b\subseteq\mathcal S_{b'}$. The frontiers themselves need not be nested: a previously maximal design may become dominated. The attainable requirement region, however, is monotone. In the common quotient order, define
\[
\mathcal A_b=\{q:\exists\mathbf L\in\mathcal S_b,
\ q\preceq_{EV}[\mathbf L]\}.
\]
Then $\mathcal A_b\subseteq\mathcal A_{b'}$. A more general version records independent $E$- and $V$-requirements rather than only those represented by existing designs. For fixed targets $(e_*,v_*)$, the set of budgets admitting a design that meets both is upward closed, and in a scalar budget model its infimum defines a minimum-cost threshold (not necessarily attained). This supplies an operational interpretation of a family of E/V boundaries as resources vary. Strict growth, smooth curves, and excluded regions are additional facts to establish, not consequences of nesting. \Cref{fig:budget-frontiers} illustrates one possible numerical presentation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.15cm,y=1.05cm,>=Latex, every node/.style={font=\small}]
  \fill[black!5] (0,0) -- (0,4.4) arc[start angle=90,end angle=0,x radius=8.51cm,y radius=4.62cm] -- cycle;
  \fill[black!6] (0,0) -- (0,3.4) arc[start angle=90,end angle=0,x radius=6.67cm,y radius=3.57cm] -- cycle;
  \fill[black!9] (0,0) -- (0,2.4) arc[start angle=90,end angle=0,x radius=4.83cm,y radius=2.52cm] -- cycle;
  \draw[thick] (0,4.4) arc[start angle=90,end angle=0,x radius=8.51cm,y radius=4.62cm];
  \draw[thick,dashed] (0,3.4) arc[start angle=90,end angle=0,x radius=6.67cm,y radius=3.57cm];
  \draw[thick,densely dotted] (0,2.4) arc[start angle=90,end angle=0,x radius=4.83cm,y radius=2.52cm];
  \draw[->] (0,0) -- (7.95,0) node[right] {$E$};
  \draw[->] (0,0) -- (0,4.85) node[above] {$V$};
  \node[anchor=south west] at (2.2,2.08) {$b_1$};
  \node[anchor=south west] at (3.1,2.92) {$b_2$};
  \node[anchor=south west] at (4.1,3.74) {$b_3$};
  \node[anchor=north east] at (7.8,4.75) {$b_1<b_2<b_3$};
\end{tikzpicture}
\caption{Schematic resource-constrained $E/V$ boundaries for three increasing budgets. The nested shaded regions depict attainable requirements in a hypothetical numerical presentation. Their smooth boundaries, strict growth, and particular shapes are illustrative; only inclusion of the attainable regions follows from increasing the budget in the fixed comparison class.}
\label{fig:budget-frontiers}
\end{figure}

In particular the conjectured trilemma concerns a budget and independently specified requirements whose pairwise attainability has been demonstrated but whose joint attainment is excluded. The Pareto construction organizes such results; it does not establish them.

\paragraph{A feature-based model}
The formal definition of $\mathrm{Frontier}_{EV}(\mathcal{S})$ in \Cref{def:ev-frontier-def} is only meaningful once we fix a \emph{design space} $\mathcal{S}$. If $\mathcal{S}$ were taken to be ``all languages,'' the preorder becomes too unconstrained to support clean statements. As in physics, we therefore begin with a deliberately simplified model class: a finite family of languages generated from a common core by toggling a small set of features.

\paragraph{Core calculus}
Fix a baseline core $L_0$ (for exposition, STLC with products and unit is sufficient; see \cref{sec:ev-orders}).
We will generate variants by adding features on top of $L_0$.
This does not assert that all real languages are STLC extensions; it asserts only that STLC is a clean reference point in which $E$ and $V$ are well-understood.

\paragraph{Feature set}
Let $\mathsf{F}$ be a finite set of feature symbols.
For concreteness, we use the following six knobs, each of which is standard in the PL literature and has well-known effects on expressiveness and verification:
\begin{align*}
\mathsf{F}\;=\;\{\;&\mathsf{rec} &&\text{(general recursion / partiality)},\\
                &\mathsf{state} &&\text{(mutable references / heap state)},\\
                &\mathsf{ctrl} &&\text{(first-class control / continuations)},\\
                &\mathsf{poly} &&\text{(parametric polymorphism)},\\
                &\mathsf{dep}  &&\text{(dependent types / propositions-as-types)},\\
                &\mathsf{refl} &&\text{(reflection / staging / metaprogramming)}\;\}.
\end{align*}

\paragraph{Feature-generated languages}
For a subset $X\subseteq\mathsf F$, an implementation $L_X$ (when admissible) adds the features in $X$ to the baseline, with explicitly specified formation rules, operational semantics and observations. Compatibility is not automatic: unrestricted recursion and dependent proofs, for example, require a discipline separating partial programs from total evidence. Distinct feature sets may be intertranslatable, while a feature may acquire a different meaning in combination with another. Thus we distinguish parameters from realizations.

\begin{definition}[Feature-selection lattice]
\label{def:feature-lattice}
The feature parameter space is $(\mathcal P(\mathsf F),\subseteq)$, a finite Boolean lattice with joins $X\cup Y$ and meets $X\cap Y$. Its points index proposed extensions, not necessarily distinct or admissible semantic languages.
\end{definition}

The admissible subset need not be a sublattice. Nor does the semantic image of this parameter space inherit its Boolean structure. Along a chain of compatible conservative extensions, the inclusion translation may witness a weak expressive improvement; strictness requires a separate non-eliminability argument. A feature count is consequently a useful experimental control, not a universal expressive score. This scaffold allows the investigation of alternative trajectories, including changes in verification discipline while the expressive syntax is held fixed.

For example, adding polymorphism before references and adding references before polymorphism lead to the same feature selection, but a sound inference discipline for the combined language must account for their interaction (as in value restrictions for generalization). Likewise, adding unrestricted recursion to a dependently typed language requires a choice about its role in the proof calculus, not merely a union of syntactic rules. The order of design decisions may affect implementation cost even if the final formal languages coincide. These examples motivate testing the semantics and resource requirements at each admissible point, rather than assigning a fixed expressive increment to each feature.

\paragraph{Verification disciplines as part of the design}
A language design in the EVT is not just $L_X$ but a pair $(L_X,\mathcal{T})$ where $\mathcal{T}$ is a checkable verification discipline for $L_X$ (\Cref{def:type-verifiability}).
The same core language may admit multiple verification regimes (ranging from simple type safety to rich dependent correctness). To keep the model lightweight, we parameterize verification by a small set of \emph{regimes} rather than trying to model all proof assistants.

\begin{definition}[Verification regimes]
\label{def:verification-regimes}
Let $\mathsf{R}$ be a finite set of verification regimes. For example:
\begin{itemize}
  \item $\mathsf{R}_{\mathsf{ST}}$: simple safety typing (progress/preservation).
  \item $\mathsf{R}_{\mathsf{HM}}$: inference-oriented polymorphic typing (Hindley--Milner-style).
  \item $\mathsf{R}_{\mathsf{Dep}}$: dependent typing with explicit proofs (proof-carrying).
  \item $\mathsf{R}_{\mathsf{Auto}}$: dependent typing plus significant automation/inference/search.
\end{itemize}
For each admissible $X\subseteq \mathsf{F}$ and each $r\in\mathsf{R}$, designate a corresponding discipline $\mathcal{T}_{X,r}$ when meaningful.
\end{definition}

\begin{definition}[The controlled design space $\mathcal{S}$]
\label{def:design-space-S}
Define the design space
\[
\mathcal{S} \;=\; \{\, (L_X,\mathcal{T}_{X,r}) \mid X\subseteq \mathsf{F},\ r\in\mathsf{R},\ (X,r)\ \text{is admissible}\,\}.
\]
We study $\mathrm{Frontier}_{EV}(\mathcal{S})$ with respect to the preorders $\preceq_E$ and $\preceq_V$ from \Cref{sec:ev-frontier}.
\end{definition}

\paragraph{How the ``curve'' picture is recovered}
Within $\mathcal{S}$, the Pareto frontier $\mathrm{Frontier}_{EV}(\mathcal{S})$ need not be representable as a single-valued function $V=F(E)$; its image in the quotient is a set of maximal equivalence classes (an antichain; \Cref{prop:frontier-antichain}).
Nevertheless, one can still draw an intuitive boundary in $(E,V)$-coordinates by:
\begin{itemize}
  \item plotting any monotone summaries (``charts'') of $\preceq_E$ and $\preceq_V$ on $[0,1]^2$, and showing the maximal points as an envelope; or
  \item restricting attention to a single \emph{design trajectory} (a chain of admissible feature selections) and plotting the induced tradeoff along that path.
\end{itemize}
This preserves the explanatory value of the ULC/STLC endpoints while keeping the formal object of study order-theoretic.

\paragraph{Bridge to the three failure states}
The feature-lattice model supplies a setting for investigating why the three scenario failures in \Cref{sec:evt-failures} are not arbitrary stories. Candidate moves toward higher $E$ include adding features such as $\mathsf{rec}$, $\mathsf{state}$, $\mathsf{ctrl}$, and $\mathsf{refl}$. Candidate moves toward stronger verification include adopting $\mathsf{R}_{\mathsf{Dep}}$ and $\mathsf{R}_{\mathsf{Auto}}$. Where jointly demanded requirements are incompatible, the three failures describe possible responses. Whether a particular combination actually improves $E$ or $V$, and whether it forces a cost elsewhere, must be checked using the specified semantics and task coverage.

\begin{table}[t]
\centering
\small
\caption{A few landmark points in the controlled design space $\mathcal{S}$. These are illustrative ``coordinates'' for the reader, not a classification of real languages.}
\label{tab:landmarks}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Name (informal)} & \textbf{Features $X\subseteq\mathsf{F}$} & \textbf{Verification regime} \\
\midrule
STLC (baseline) & $\emptyset$ & $\mathsf{R}_{\mathsf{ST}}$ \\
ML-like (practical FP) & $\{\mathsf{rec},\mathsf{poly},\mathsf{state}\}$ & $\mathsf{R}_{\mathsf{HM}}$ (plus safety typing) \\
Coq/Agda-like (proof-carrying) & $\{\mathsf{dep}\}$ (often w/ inductives) & $\mathsf{R}_{\mathsf{Dep}}$ (explicit proofs) \\
Coq+automation (search-heavy) & $\{\mathsf{dep}\}$ & $\mathsf{R}_{\mathsf{Auto}}$ \\
MAXlang\texttrademark{} (toy) & $\{\mathsf{rec},\mathsf{state},\mathsf{ctrl},\mathsf{poly},\mathsf{dep},\mathsf{refl}\}$ & $\mathsf{R}_{\mathsf{Dep}}$ (no hidden search) \\
\bottomrule
\end{tabular}

\end{table}

\subsection{The Turing Tarpit and Real-life Programming Languages}
\label{sec:turing-tarpit}

The EVT Trilemma does not assert a conservation equality of the form ``high $E$ implies low $V$'' in all regimes. In particular, there exist computational regimes with \emph{both} low expressiveness and low verifiability. Herein lies the infamous \emph{Turing tarpit}: a setting in which ``everything is possible'' in principle (often even Turing completeness), but very little is \emph{practically} expressible or maintainable.

\medskip

The classic slogan is due to Perlis \cite[Epigram~54]{Perlis1982Epigrams}:
\begin{quote}
\emph{``Beware of the Turing tarpit in which everything is possible but nothing of interest is easy.''}
\end{quote}
The point is that a language can be universal while still being ``low $E$'' in the macro-expressiveness sense: it may lack compositional abstraction mechanisms (modules, higher-level control constructs, data abstraction, hygienic macros, etc.), so that large programs devolve into ad hoc encodings. At the same time, it can be ``low $V$'' because it provides little static structure for ruling out errors or stating invariants.

\paragraph{Examples}
Shell scripting languages (e.g.\ \texttt{sh}/\texttt{bash}) are expressive enough to orchestrate powerful computations via external processes, but their semantics are brittle (stringly-typed data, implicit coercions, dynamic failure modes) and they offer weak static guarantees. Esoteric languages such as Malbolge (whose original specification has finite memory) illustrate the practical extreme: computation is possible, but the language is intentionally hostile to human reasoning and compositional development.

The tarpit clarifies what the EVT failure modes are \emph{not}. Girard/Tarski/Landin-style failures concern what happens when one pushes toward the upper-right boundary (high $E$ and high $V$) while trying to retain the relevant ``three C's'' constraints. Many real languages may occupy regions away from the conjectured boundary: they trade away maximal verification, maximal expressiveness, or both, to remain usable and implementable. The tarpit is the opposite corner: not an advanced boundary failure, but a regime where both axes are weak and the ``theoretical universality'' is an unhelpful consolation.

The Turing tarpit reminds us that low-$E$ and low-$V$ regimes are common. The three boundary failure states (Girard/Tarski/Landin) illustrate how particular demands made while pushing ``up and right'' can encounter structural limits. The natural question is therefore: \emph{where do most real languages sit in practice?}

\medskip

\paragraph{A caveat about ``placing'' languages}
We do not claim a canonical embedding of real languages into a numeric $[0,1]^2$ plane. Our formal object is the preorder frontier $\mathrm{Frontier}_{EV}(\mathcal{S})$ (\Cref{sec:ev-frontier}), and any picture is necessarily a \emph{chart} (a monotone summary) plus a choice of which aspects of a language one is treating as the ``language'' (core calculus vs.\ full ecosystem, standard library, tooling, and idioms). What follows is, therefore, an intentionally informal calibration for the reader.

\paragraph{High $E$, low $V$: dynamic and reflective families}
Languages in the Lisp/Scheme lineage are often experienced as ``high expressiveness'' due to macros, reflection, and flexible evaluation models. Their static verifiability is often weaker in everyday use, either because the core is dynamically typed or because much behavior is pushed into runtime conventions.
This is not a defect; it is a deliberate choice that prioritizes rapid abstraction and metaprogramming over strong static guarantees.

\paragraph{High $V$, lower $E$: inference-oriented typed families}
ML-style languages (and related inference-heavy typed traditions) often sit closer to the ``high verifiability'' corner: strong static typing, principled inference, and a well-developed metatheory yield robust safety guarantees with relatively low annotation burden. The corresponding cost is that certain expressive moves (unrestricted reflection, highly dynamic patterns, and some forms of control) are either discouraged, encoded indirectly, or require explicit machinery that changes the programming model.

\paragraph{Balanced regimes: systems languages under pressure}
Many widely-used languages aim for a pragmatic middle: significant expressiveness, but with a strong enough static structure to make large systems reliable.
Rust is an explicit attempt to push verifiability upward (memory safety and aliasing discipline) without sacrificing systems-level expressiveness.
C++ sits differently: it is extremely expressive and performant, but its verifiability story often relies heavily on discipline, tooling, and conventions rather than uniform static guarantees.
Both illustrate the central EVT point: ``balance'' typically means distributing burden across language design, compiler checks, libraries, and human process rather than maximizing a single axis in isolation.

\medskip

\paragraph{Why empirical placement is future work}
A serious, quantitative account of where languages lie would require choosing operational measures.
Even within our controlled model $\mathcal{S}$ (\Cref{sec:design-space-S}), one could imagine multiple levels of sophistication:
\begin{itemize}
  \item \textbf{Feature counts/capability profiles.} Investigate feature and capability profiles, checking monotonicity against the semantic order; measure $V$ by the coverage of shared verification tasks under the intended discipline.
  \item \textbf{Human-facing measures.} Collaborate with HCI researchers to operationalize comprehensibility/interaction cost using established frameworks (e.g.\ cognitive dimensions) rather than anecdotes.
  \item \textbf{Cost/complexity measures.} Refine the notion of ``verification/evaluation cost'' using axiomatic complexity measures in the sense of Blum, while keeping the concrete cost model fixed \cite{Blum1967ComplexityAxioms}.
\end{itemize}
We treat such measurement programs as important but orthogonal: the EVT thesis concerns the existence and character of the boundary, not a definitive cartography of all languages.

\subsection{The Odd Dual Nature of Functional Programming Languages}
\label{sec:dual-nature}

The EVT Hypothesis sheds light on why the project of functional programming has produced two main language families with differing semantics. On the one hand, the Lisp/Scheme tradition has cultivated considerable metalinguistic expressiveness, allowing programmers to construct entire languages within the host language itself. On the other hand, the ML/Haskell tradition has cultivated increasingly sophisticated static reasoning principles, allowing programmers to establish substantial guarantees about their programs prior to execution. Of particular interest to the EVT are the attempts of each tradition to acquire the characteristic strengths of the other.

Typed Racket starts with a language in which a library author can extend the notation available to clients. How much static assurance can we obtain while continuing to use such libraries? MetaOCaml starts with a language in which a library author can specify the type of a function independently of its clients. Can the library export an operation that \emph{constructs} functions while giving its clients a comparable guarantee about the results? The apparent duality concerns the direction of these two design projects. To see how far it goes, we follow the construction of a single function.

\paragraph{The object of verification}
Suppose that a library specializes an array accessor at a given integer $j$. In schematic quotation notation the requested result is
\[
  G(j)=\langle\lambda a.\,\mathsf{readAt}(a,j)\rangle .
\]
Here $\mathsf{readAt}$ uses zero-based checked indexing on integer arrays, and the generator inserts the requested index as a literal. The programmer requesting $j=3$ wants the fourth element of any array long enough to have one. A generator could return a well-typed function that always reads the third element. It could also produce the right function for every request it finishes, yet loop on the request $j=3$.

Fix a set $J$ of requests and an interface at which a completed program is delivered. For a deterministic generator write $G(j)\Downarrow P$ for successful delivery. Write $W_A(P)$ when $P$ is well scoped relative to the declared imports and has type $A$. Two different promises are
\[
\begin{aligned}
 \mathsf{SafeOut}_A(G)
    &\ \Longleftrightarrow\ \forall j\in J\ \forall P\
          (G(j)\Downarrow P\ \Longrightarrow\ W_A(P)),\\
 \mathsf{Produces}_A(G)
    &\ \Longleftrightarrow\ \forall j\in J\ \exists P\
          (G(j)\Downarrow P\ \land\ W_A(P)).
\end{aligned}
\]
A generator that rejects every request meets the first condition. Even the second permits the off-by-one error. For $A=\mathsf{IntArray}\to\mathsf{Int}$ we additionally want, for every $j\in J$, program $P$ and array $a$,
\[
   G(j)\Downarrow P\ \land\ 0\le j<|a|
     \quad\Longrightarrow\quad P(a)\Downarrow a[j].
\]
One can separately specify the response to an invalid index and bound the cost of generation or execution. Moving the delivery point from the raw output of a transformer to the output accepted by a checker changes the meaning of both promises.

\paragraph{Typed Racket and the expansion boundary}
Occurrence typing lets a familiar dynamic idiom survive the introduction of static types. If a variable holds either a string or an integer, a successful string predicate can justify applying a string operation to it within the corresponding branch~\cite{Tobin2008TypedScheme}. With a macro there is an additional question. At which phase does the operation occur?

Consider two defective ways of constructing the accessor. Let $\mathsf{emit}$ return syntax and let $\underline{j}$ stand for insertion of a computed integer literal.
\[
\begin{aligned}
 G_1&:\quad \mathsf{let}\ j=1+\texttt{"two"}\ \mathsf{in}\
              \mathsf{emit}\,\langle\lambda a.\,\mathsf{readAt}(a,\underline{j})\rangle ,\\
 G_2&:\quad \mathsf{emit}\,\langle\lambda a.\,\mathsf{readAt}(a,1+\texttt{"two"})\rangle .
\end{aligned}
\]
In $G_1$ the transformer has to perform the bad addition. In $G_2$ it can finish its work simply by constructing syntax. In the usual Typed Racket module discipline the type checker examines the expanded expressions of the run-time phase. A locally defined macro's transformer body lies outside that check. Thus $G_1$ can fail while the expander runs, whereas the type checker at a typed use site can reject the expansion of $G_2$~\cite[Sec.~8.6]{TypedRacketGuide}. An independently typed helper imported for use at expansion time can itself have a static guarantee.

What has the type checker learned from a successful use? It has checked the expressions produced in that context. The same transformer, given different syntax or used in a different lexical context, may generate an entirely different program. An author who wants to promise that every use satisfying a published grammar will expand successfully has assumed a further obligation.

\paragraph{Where a contract takes effect}
Now let the generated accessor call an untyped function declared to return an integer. In Deep Typed Racket a higher-order contract can wrap the imported function. The boundary crossing installs the wrapper, while a later call can expose a bad result and assign blame. In Shallow mode, checking the shape of a function on entry leaves checks on its results to the typed code that uses them. In Optional mode type annotations supply static information without adding these dynamic protections~\cite[Sec.~6.3]{TypedRacketGuide}.

This distinction affects the architecture of a frequently used library. A single import may service millions of calls. The cost depends on what crosses the boundary and what the clients do with it. Greenman's comparison on the GTP benchmarks reports a median worst-case overhead of about $3\times$ relative to untyped execution when Deep and Shallow strategies are available together~\cite[Table~2]{Greenman2022Deep}. The measurement concerns execution of mixed programs. The work of the macro expander is a separate entry in the cost of our accessor.

\paragraph{MetaOCaml and the scope of generated code}
In MetaOCaml a library can assign the generator itself a type of the form
\[
   G:\mathsf{Int}\longrightarrow
        \mathsf{Code}(\mathsf{IntArray}\to\mathsf{Int}).
\]
Quotation constructs code values. Splicing combines them by inserting a fragment into a larger quotation. Cross-stage persistence allows a present value, here $j$, to occur in the future computation. Code generation can take place when an already compiled application receives $j$~\cite{Kiselyov2026Meta}. Both malformed additions above can be rejected when typing the generator, including the addition inside a quotation whose construction might never be requested. The type of the index still leaves the relation between $j$ and the future array length open.

\paragraph{What a type forgets about a fragment}
While constructing $\langle\lambda x.\,x+1\rangle$, a generator can manipulate a fragment for $x$ of type $\mathsf{Code}(\mathsf{Int})$. Suppose it saves that fragment in a mutable cell and retrieves it after leaving the binder. Inserting it into an unrelated quotation would leave the original binding behind. A new integer variable with the same printed name cannot supply the missing binding.

Earlier versions of MetaOCaml used environment classifiers to restrict where open code could be run. Their parameters also appeared in signatures for structures containing code, and they could not track every escape of an individual binder through effects. BER MetaOCaml removed the classifiers and introduced dynamic scope-extrusion checks during generation~\cite[Sec.~5.2]{Kiselyov2014BER}. This change simplified the use of ordinary ML modules to organize generators. It also means that a well-typed generator can encounter a scope exception. The exception can protect $\mathsf{SafeOut}$ at the interface for completed closed code while preventing $\mathsf{Produces}$.

\paragraph{When adding zero matters}
Lee, Xie, Kiselyov, and Yallop give a particularly instructive example in their analysis of scope checks in the presence of effect handlers~\cite[Listings~9--10]{Lee2026Scope}. A handler receives an open fragment referring to a variable $x$ whose binder belongs to the suspended computation. Consider two ways of resuming that computation.
\begin{enumerate}[label=(\roman*),leftmargin=2.5em]
  \item Return the fragment to the continuation. The binding context is restored before the fragment is used to build more syntax.
  \item First construct code for the sum of the represented integer and zero. Return this new fragment to the same continuation.
\end{enumerate}
In their model of the eager check, the first succeeds. The second can fail because constructing the addition triggers a check while the binder is still suspended. Both would have produced safe final code. A policy that takes the continuation into account can admit cases lost by the eager policy.

At the level of the future computation the equation $x+0=x$ is unexceptional. At the level of the generator, the two constructions are distinguishable by a context that observes whether generation succeeds. Applying the contextual equivalence of \cref{def:contextual-equivalence} therefore requires a decision about \emph{whose} observations the transformation must preserve. The library writer and the eventual user of an integer function have access to different observations.

\paragraph{From one expansion to a family of programs}
We can isolate the cost of asking a question about \emph{all} requests even if every generator terminates and one can check each output immediately.

\begin{proposition}[Uniform validity of generated syntax]\label{prop:uniform-generation}
Let $W$ be a decidable predicate on raw syntax with fixed witnesses $P_+$ and $P_-$ satisfying $W(P_+)$ and $\neg W(P_-)$ respectively. Consider a class of total generators on $\mathbb N$ in which, given a machine and its input, one can effectively construct a generator that branches between these witnesses according to whether the machine halts within the supplied number of steps. On this class, $\forall u\,W(G(u))$ is undecidable and admits no sound and complete system of finite certificates with a total computable checker.
\end{proposition}
\begin{proof}
For a machine $M$ and input $z$, construct $G_{M,z}(u)$ by simulating $M(z)$ for at most $u$ steps. Return $P_-$ if the simulation observes halting and $P_+$ otherwise. Every such generator is total. All its results satisfy $W$ exactly when $M(z)$ never halts. A decision procedure would therefore decide nonhalting. A sound and complete certificate system would recognize nonhalting by enumerating finite certificate strings and running the checker on each, contradicting the fact that nonhalting is not computably enumerable~\cite{Rogers1967}.
\end{proof}

For this family a single bad request witnesses failure. One can search for it simply by running the generator on successive integers. To obtain a positive guarantee a language designer has at least two options. A final checker may reject a bad expansion, protecting the code that clients receive. Alternatively, typed constructors can exclude $P_-$ from the class of representable outputs. In the latter case the hypothesis permitting the branch to $P_-$ fails. This explains how a language can certify an entire family of outputs by construction without deciding the universal property for arbitrary generators.

\Cref{tab:dual-nature} compares the two approaches at each point where a client might rely on such a guarantee.

\begin{table}[htbp]
\centering
\small
\caption{The dual approaches to metaprogramming. Each guarantee concerns a specified stage.}
\label{tab:dual-nature}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Question} & \textbf{Typed Racket} & \textbf{BER MetaOCaml}\\
\midrule
What does the library construct? & Syntax for expansion in a client's context. & Typed code values that can be combined with other fragments.\\[4pt]
What is checked statically? & The expanded run-time expressions at a typed use site. & The generator, including types of quotations and splices.\\[4pt]
Where can construction fail? & During transformer execution or checking of the expansion. & During generation, for instance when open code escapes its binding context.\\[4pt]
What must the client still establish? & That the expansion fulfills the requested operation and that interactions with untyped code meet the required contract. & That generation succeeds on the intended requests and the resulting program computes the specified function within budget.\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{The three C's revisited}
For \emph{correctness}, rejecting an ill-typed expansion is a successful exercise of the guarantee. Releasing an ill-scoped executable under a promise of closedness would violate it. For \emph{compilability}, a diverging expander can block the build, whereas a generator called by an already running application can diverge after the build has succeeded. For \emph{comprehensibility}, the maintainer must determine which stage owns a fault before deciding where to intervene.

Take the accessor once more. A test reports that the third element was returned in place of the fourth. A caller supplying $2$ to the correct generator and a generator subtracting one from the correct request $3$ can leave the maintainer with \emph{identical residual code}. Suppose the library contract fixes zero-based indexing and the permitted repair must correct the faulty source site. No inspection of that code alone can distinguish the two repairs. Recording the request at the generation boundary distinguishes them immediately. The record can be discarded for execution and still be indispensable for diagnosis given these observations.

This is where the odd dual nature of functional programming languages discussed in the companion paper on constructive gauge theory~\cite{Kaminsky2026Geocomp} bears on Landin's Revenge (\ref{sec:landins-revenge}). The two traditions have each enlarged what their users can express and check. A user who has to repair the result may need to understand the construction process, the program it delivered, and the correspondence between them. The interface between stages determines how much of that correspondence survives.

\subsection{Attack Vectors Against the EVT}
\label{sec:attack-vectors}

One might ask whether a clever adversary could ``route around'' the EVT guardrails by hiding expressiveness or proof burden behind indirection. The EVT predicts that, in the designated boundary regimes, they can \emph{move} the difficulty around but cannot remove it while retaining all the specified requirements.  In an established obstruction regime, attempts to meet incompatible demands may lead to one of the three failure states: loss of correctness, loss of compilability, or loss of comprehensibility.

\medskip

\paragraph{Threat model} Imagine an adversary with excellent taste in type theory. Their goal is to build a language that \emph{appears} to be simultaneously highly expressive, highly verifiable, and still friendly to humans and compilers (the three C's). What tricks might they try?

\newcommand{\AttackVector}[4]{%
\item \textbf{#1}
\begin{description}[leftmargin=1.5em, labelindent=0pt, style=nextline, itemsep=0.3em, topsep=0.3em]
  \item[Attack.] #2
  \item[Why it does not bypass the EVT (in an obstructed regime).] #3
  \item[Heuristic detector.] #4
\end{description}
}

\begin{enumerate}[leftmargin=2.2em]
  \AttackVector
    {Meta-languages and language embedding.}
    {Keep a tiny surface syntax that looks harmless, while embedding a full proof language inside the meta-level through macros, reflection, staging, or quotation.}
    {Staging and reusable proofs can genuinely reduce workload. But if the designated proof obligations still require a resource beyond the fixed budget, relocating them to a meta-language does not by itself remove the obstruction. The compiler may have to normalize or check large meta-generated artifacts (loss of \emph{compilability}), or the user may have to reason about the meta-language to debug failures (loss of \emph{comprehensibility}).}
    {Measure whether elaboration or certificate-derivation size grows rapidly even when surface programs remain small; include reusable artifacts and preprocessing in the cost model.}

  \AttackVector
    {Type-level computation disguised as ``just types.''}
    {Allow type-level recursion, type families, implicit search, or dependent evaluation so that the type layer computes like the value layer, hiding substantial computation inside apparently simple signatures.}
    {Unrestricted computation in a trusted proof calculus can cause the specific inconsistencies discussed in \cref{sec:girard-type-system}; unrestricted automatic inference can incur the obstruction in \cref{sec:tarski-compiler}. Stratification, termination conditions, and explicit proofs can prevent these failures. Whether they reduce $E$, $V$, or tractability in a designated comparison is a separate question.}
    {Look for large derivations, high dependency width, and failures of locality of reasoning; these are candidate indicators, not necessary conditions.}

  \AttackVector
    {``Semantics without syntax'': magical inference.}
    {Remove annotations and ask the compiler to infer nearly everything---types, proofs, equalities, coercions---so that the user writes pleasant code while the toolchain silently performs deep theorem proving.}
    {This is the demand of \cref{sec:tarski-compiler} in disguise when full coverage of undecidable obligations is required. A sound terminating compiler can refuse unresolved cases; a search-heavy compiler may instead incur loss of \emph{compilability}, and opaque errors may impair \emph{comprehensibility}. Better inference can also improve all three practical targets in a restricted domain.}
    {Long inference chains and non-local error explanations may be associated with large derivations and wide dependency structure, a relationship to be tested rather than assumed.}
\end{enumerate}

\paragraph{Locality of diagnosis}
An inference engine can leave the programmer with a single missing annotation and still make its location or value difficult to discover. In the array example of \cref{sec:dual-nature}, even the entire generated function fails to identify the source of the error. One way to test the proposed inference strategy is to ask what information the programmer needs in addition to the diagnostic, and whether the system makes that information available.

\medskip
\noindent
\textit{Takeaway.} ``Cheating'' strategies may change \emph{where} the cost appears: in the compiler, in the proof artifacts, or in the user's head. The EVT conjectures that in the designated boundary regimes we cannot avoid paying it somewhere while retaining the specified requirements.

\paragraph{Criteria for a successful attack}
Fix the baseline design, admissible tasks, trusted base, and resource requirements before attempting the attack. If a new design meets the three independently specified requirements without altering them, it refutes that specialization of Part~(B). Improvements in sharing, inference, abstraction, or compilation are genuine candidates; a cost migration must be demonstrated, not presumed. These stress tests therefore motivate experiments as well as failure scenarios.

\section{Beyond Programming Languages}
\label{sec:beyond-programming}

As illustrated above, restricting a calculus to strongly normalizing terms establishes a termination guarantee while excluding unrestricted recursion. Reflection and metaprogramming can enlarge the available contexts and change the cost of preserving semantic guarantees.  The natural question is whether other \emph{computational formalisms} exhibit analogous tradeoffs once they are pushed toward physical or mathematical fidelity.

\medskip

We emphasize that any such analogy is \emph{discipline-dependent}: what counts as ``expressiveness,'' ``verifiability,'' and ``tractability'' depends on the computational regime under study.  The EVT thesis here is not a literal transfer of PL theorems to physics, but a claim that similar boundary phenomena recur when one demands (a) a rich model class, (b) controlled guarantees, and (c) feasible computation.

\subsection{Geometric Numerical Integration}
\label{sec:geometric-integration}

Consider an autonomous Hamiltonian system with symmetry, Hamiltonian $H$, symplectic form $\omega$, and momentum map $J$. An exact evolution map preserves the relevant structures. In numerical integration, however, we wish to approximate this evolution without necessarily solving the full Hamiltonian dynamics at each step. Three desirable requirements for a discrete evolution map $\Phi_h$ are
\[
\Phi_h^*\omega=\omega,\qquad H\circ\Phi_h=H,\qquad J\circ\Phi_h=J.
\]
The Ge--Marsden obstruction shows how demanding this combination can be. Under the appropriate equivariance, reduction, and nonintegrability hypotheses for the reduced Hamiltonian dynamics, an energy-, symplectic-, and momentum-preserving method is restricted to the exact dynamics up to time reparametrization and a symmetry phase~\cite[pp.~135--136]{GeMarsden1988}. This does not exclude effective symplectic methods: they often preserve a nearby modified Hamiltonian over long times instead of the original energy exactly.

\paragraph{EVT reading}
Expressiveness here concerns the class of Hamiltonian dynamics admitted by the numerical formalism; verifiability is represented by exact geometric preservation; tractability concerns the freedom to implement a genuinely approximate, economical update. For the relevant nonintegrable systems the exact guarantees severely constrain that freedom. One may restrict the system class, relax exact energy preservation, or seek an implementation of the exact flow. The theorem does not assert a complexity lower bound for computing that flow, but it shows that the architectural constraint arises before such an analysis, from the geometry of Hamiltonian evolution.

\subsection{Geometric Control Theory}
\label{sec:geometric-control}

The nonholonomic integrator is the elementary control system
\[
\dot x=u,\qquad \dot y=v,\qquad \dot z=xv-yu.
\]
Writing $X=\partial_x-y\partial_z$ and $Y=\partial_y+x\partial_z$, we have $\dot p=uX(p)+vY(p)$ and
\[
[X,Y]=2\partial_z.
\]
The bracket supplies the third direction despite the availability of only two instantaneous controls; the system is controllable by composing their flows. Nevertheless, Brockett's necessary condition for smooth asymptotic stabilization excludes a smooth time-independent state feedback $(u,v)=k(x,y,z)$ that asymptotically stabilizes the origin~\cite[Theorem~1(iii)]{Brockett1983}. The map from states and controls to velocities fails to cover any neighborhood of the zero velocity: if the first two velocity components are zero, so is the third. This is a topological obstruction to the specified feedback architecture, not an inability to reach the origin. Time-dependent feedback can overcome the obstruction in this example.

\paragraph{EVT reading}
The controllable process space illustrates expressive reach; asymptotic stabilization supplies the global guarantee; and smooth autonomous feedback supplies a restricted implementation class. The obstruction shows why a computational description based solely on reachable states misses the structure of the required controller. Additional timing or controller state changes the architecture rather than simply making the same feedback law faster. This is especially close to the geometric point of view of the companion work: noncommuting compositions can supply new capabilities while altering which guarantees can be realized in a given control regime. An actual resource bound on the enlarged controller is a separate question.

\subsection{Supersymmetric Localization}
\label{sec:supersymmetric-localization}

A complementary case is supplied by supersymmetric gauge theory. In a suitable Euclidean theory, let $Q$ be a supersymmetry operator whose square generates an admissible symmetry. For a protected observable $\mathcal{O}$ with $Q\mathcal{O}=0$, consider a deformation of the action
\[
S_t=S+tQ\Psi,
\]
where $\Psi$ is chosen so that the deformation is symmetry compatible. If the action, measure, integration cycle, and observable obey the localization hypotheses (including absence of anomalous or boundary contributions), differentiation of the normalized expectation with respect to $t$ gives
\[
\frac{d}{dt}\langle\mathcal{O}\rangle_t=0.
\]
The deformation can then be taken to a localization limit in which the computation reduces to contributions from a distinguished locus, with fluctuation factors. In Pestun's construction for supersymmetric gauge theory on $S^4$, this gives matrix-model expressions for partition functions and certain supersymmetric Wilson loops~\cite[Eqs.~(1.3--1.4)]{Pestun2012}.

\paragraph{EVT reading}
Rather than comparing different theories or different observables merely by their numerical cost, localization identifies a structure-preserving reduction for a specified observable sector. The expressive generality of the original class of fields and observables does not by itself imply that all these observables can be localized. The extra algebraic structure enables exact protection and a reduced computational representation for selected quantities. It illustrates how a restriction on the observable sector or a special symmetry can recover control without removing the full physical dynamics. It does not imply that the remaining finite-dimensional integral is always easy, nor that supersymmetry reduces the expressiveness of the entire theory.

\subsection{Fault-tolerant Quantum Computation}
\label{sec:eastin-knill}

A quantum error-detecting code encodes logical degrees of freedom into physical subsystems. Transversal encoded gates act separately on the corresponding physical subsystems (for multiple blocks, on corresponding groups of subsystems), avoiding the spread of a single fault across multiple subsystems within a code block. This makes transversality an attractive implementation principle for fault-tolerant circuits.

The Eastin--Knill theorem establishes an incompatibility: for a finite-dimensional code detecting arbitrary errors on any single physical subsystem, no universal encoded gate set can consist entirely of transversal gates~\cite{EastinKnill2009}. In particular, simply adding more transversal logical gates cannot recover universality under the exact error-detection hypotheses. Universal fault-tolerant constructions therefore use additional mechanisms, such as state injection and code switching, rather than relying exclusively on a universal transversal gate set for one fixed code.

\paragraph{EVT reading}
Logical universality is the expressive target, error detection is the protective guarantee, and transversality constrains the allowed implementation. The result does not assert that all universal fault-tolerant schemes have a particular asymptotic cost. It identifies a representation-theoretic constraint on how the computational operations can be realized in the protected encoding. The extra mechanisms alter the resources and composition rules of the architecture; they do not simply solve a harder instance of the same decision problem. The distinction between native quantum realization and classical simulation is a distinction of operational semantics and resource profiles, not a claim of hypercomputation. Noncommutativity alone does not imply unverifiability; the obstruction here follows from the specific coding and gate requirements. This example requires no particular interpretation of quantum mechanics.

\paragraph{Quantum programming languages and formal verification}
The interaction between physically admissible operations and type-theoretic verification is already an active subject in quantum programming-language research. Riley proposes a bunched dependent type theory with linear type formers for expressing quantum circuits and ordinary identity types for reasoning about their properties; the related work of Myers, Riley, Sati, and Schreiber explores linear homotopy type theory (LHoTT) as a programming and certification language for classically controlled quantum computation with topologically protected gates~\cite{Riley2023QuantumVerification,MyersRileySatiSchreiber2023LHoTT}. On the resource side, Colledan and Dal Lago develop a type-based analysis of quantum circuit description languages that derives upper bounds for measures such as circuit width, depth, and gate count~\cite{ColledanDalLago2025ResourceEstimation}. These approaches are particularly relevant to EVT because the expressive facilities, verification discipline, and resource model are not merely abstract axes: they can be specified within a concrete language and evaluated against its operational semantics. They may recover guarantees or improve resource bounds without sacrificing expressive facilities, and thus provide candidate settings for testing, rather than presupposing, the trilemma.

\medskip

These four case studies are not meant to prove the general EVT Trilemma. Invariant preservation, stabilization, protected observables, and error detection are domain-specific guarantees, not interchangeable definitions of algorithmic verifiability; likewise, restrictions on an implementation architecture need not by themselves supply a complexity bound. The point is that geometry, topology, symmetry, and encoding can constrain computational design before we ask about the cost of an algorithm.

\par\bigskip
\subsection{Toward a Mathematical Theory of EVT}
\label{sec:mathematical-future}

What would a mathematical theory of EVT have to explain? Consider two operations. A programmer substitutes a fragment of code into a quotation. A physicist joins two paths along which a state is transported. In each case we can ask what information about the pieces suffices to determine the observations on the composite. Then we can ask a harder question. If we have evidence for a claim about each piece, under what conditions can we construct evidence for the claim we actually want about the composite, and at what cost?

We would like to understand how far these questions can be treated together. Several approaches suggest themselves. Each makes a different choice about which structure is primitive.

\paragraph{Categorical semantics and internal languages}
One starting point is the collection of judgments that make sense in a computational system. What counts as a variable, which expressions can be substituted for it, which processes can be composed, and which equations survive substitution? A category of contexts and substitutions with suitable additional structure admits an internal language in which some of these questions become questions of type formation and derivability~\cite{Jacobs1999CLT}. Conversely, the syntax of a specified calculus can provide a category in which to study its extensions.

The finite example of \cref{sec:symbolic-closure} suggests a first test. Let $q:X\to Q$ be the quotient for the old operations and observations. An additional operation $g:X\to X$ acts on this quotient precisely when the dashed arrow can be filled in so that the square commutes.
\[
\begin{tikzcd}[column sep=3.5em,row sep=1.5em]
X \arrow[r,"g"] \arrow[d,"q"'] & X \arrow[d,"q"]\\
Q \arrow[r,dashed,"\bar g"'] & Q
\end{tikzcd}
\]
Indeed, $\bar g(q(x))=q(g(x))$ is well defined exactly when $g$ preserves the equivalence represented by $q$. In \cref{ex:register-closure}, right shift distinguishes $0$ and $2$ after the old parity quotient has identified them. The missing arrow diagnoses a failure of that description. The calculation of $K(F,r)$ does the additional work required by Part~(A) of the EVT Hypothesis. It tells us how expensive \emph{every} sufficient replacement must be.

A geometric version of this test occurs in GCT. Retain only the conjugacy class of each of two based holonomies. Can one recover the trace of their ordered product? Take $A=\operatorname{diag}(i,-i)$ in $\mathrm{SU}(2)$. Conjugation by $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ carries $A$ to $A^{-1}$, yet
\[
  \operatorname{tr}(AA)=-2,\qquad
  \operatorname{tr}(AA^{-1})=2 .
\]
The pairs $(A,A)$ and $(A,A^{-1})$ have identical individual class data. Their relative position under a \emph{common} change of frame matters. The finite quotient and this example both identify a distinction exposed by a new context. Determining the cost of retaining enough relative information in a growing network of paths would require a representation, a precision criterion, and a family of permitted compositions.

\paragraph{Indexed verification and changes of context}
A judgment usually has hypotheses. Its evidence may use local variables, type equalities, physical boundary data, or an assumption about the environment in which a procedure runs. Suppose that to each context $\Gamma$ we assign a category $\mathcal P(\Gamma)$ of predicates and entailments. A substitution $f:\Delta\to\Gamma$ induces a change of context
\[
      f^*:\mathcal P(\Gamma)\longrightarrow\mathcal P(\Delta).
\]
An indexed category or fibration organizes these operations and the coherence of successive substitutions. Where the appropriate adjoints exist, $\exists_f\dashv f^*\dashv\forall_f$ also gives a language for relating statements in different contexts. To study the construction of proofs, we would keep track of the witnesses realizing the entailments. Passing directly to the preorder of provability forgets which proof a client has used.

Consider the sorting example in \cref{sec:landins-revenge}. A proof of sortedness for an abstract comparison satisfying specified laws can be instantiated with any comparison for which we have evidence of those laws. Now reverse the question. Given a proof for one particular comparison, which of its properties did the proof actually use? Can we recover a proof over a sufficiently general interface to admit both an ordering of integers and an ordering of records by surname? Substitution accounts for the first operation. Discovering the hypotheses under which a concrete argument generalizes is a separate problem.

A further possibility is to ask whether an expressive extension admits a translation of old judgments that preserves their interpretation, commutes with substitution, and respects a bound on the size of translated evidence. These conditions can fail separately. A translation may preserve the truth of every old assertion and still force each client to reconstruct its proofs from scratch.

\paragraph{Computational effects and modalities}
Staging makes the distinction between a value and code for a value part of the type discipline. Modal accounts of staged computation provide one way of specifying which assumptions may be used at a later stage~\cite{DaviesPfenning2001Modal}. For algebraic effects, the operations and equations of an effect theory specify what a computation can request. A handler interprets these requests in a chosen model~\cite{PlotkinPretnar2013Handlers}. Their interaction raises an EVT question suggested by \cref{sec:dual-nature}. Which equations of a staged language remain valid when an enclosing handler can suspend and resume the construction of code?

An instructive precedent comes from Sati and Schreiber's \emph{The Quantum Monadology}~\cite{SatiSchreiber2025Monadology}. They study how adjunctions on families of linear spaces induce monads and comonads for quantum programming. A measurement outcome can index the subsequent quantum state space, and classical control can depend on that outcome. One can thus ask which rules for handling an effect follow from the structure of the contexts in which it is interpreted.

For EVT, consider a circuit with a measurement and a classically controlled continuation. A list of certificates, one for each possible outcome, and a single proof parameterized by the outcome may establish the same assertion about all branches. The latter can exploit common structure. When do the permitted rules of the language admit that common proof? How does its checking cost scale with the number of successive measurements? A useful comparison would charge separately for constructing the controller, verifying the family of branches, and executing the branch selected in a run.

\paragraph{Compositionality and obstructions to descent}
Part~(B) invites a local-to-global question. Suppose we have a design meeting the expressive and verification requirements, another meeting the verification and resource requirements, and a third meeting the resource and expressive requirements. Can we assemble a single design from them?

For a precise version one needs a way of restricting a design to an interface. Suppose a system $U$ is covered by interfaces $U_i$, with specified overlaps $U_{ij}$. Write $\mathcal D(U_i)$ for a set of local realizations and assume we have consistent restriction maps. The first comparison is then
\[
  \mathcal D(U)\ \longrightarrow\
    \left\{(d_i)\in\prod_i\mathcal D(U_i)\ \middle|\
      d_i|_{U_{ij}}=d_j|_{U_{ij}}\ \text{for every }i,j\right\}.
\]
The right side consists of matching families. In a set-valued sheaf every such family has a unique gluing. If identifications are allowed up to isomorphism, one must specify the identifications and their coherence on triple overlaps. The sheaf-theoretic treatment of contextuality by Abramsky and Brandenburger gives a precedent for making the choice of contexts and the existence of global assignments mathematically explicit~\cite{AbramskyBrandenburger2011Contextuality}.

There are three separate difficulties here. Local solutions may exist but disagree on a shared interface. A matching family may fail to extend to an admissible global implementation. Finally, an implementation may exist while every realization of it exceeds the budget. The last possibility is especially interesting when the global cost depends on sharing. Two components may each fit in memory because each assumes it has the entire store. Alternatively, adding their costs may overestimate the memory needed if they share a large read-only table.

The pairwise intersections in \cref{EVT} concern complete designs meeting selected requirements. They supply neither a cover nor a restriction operation. To interpret a particular trilemma by descent we would have to construct those data and show that the resulting global realizations correspond to the designs in the original comparison. A failure to glue one chosen triple of local solutions would still leave open whether a different choice works.

\paragraph{Resource theories and quantitative semantics}
Once the admissible translations have been identified, resource theory provides a language for comparing what one design can realize using another~\cite{CoeckeFritzSpekkens2016ResourceTheory}. The choice of free operations is substantive. Erasing generation history may be harmless for a client who observes only the result of an array access. The maintainer trying to distinguish the two faulty sources in \cref{sec:dual-nature} loses the very information required for the task. A monotone for one comparison need not measure anything useful in the other.

Cost semantics offers a complementary approach. Equip derivations or programs with explicit costs and ask how the costs of their composites are calculated~\cite{DannerLicataRamyaa2015CostSemantics}. For instance, suppose we can certify an ordering once and reuse its evidence in $N$ calls to a sorting routine. The cost of constructing that evidence can be shared. Whether the checker also checks it only once depends on how the language represents and links certified components. A comparison of the two implementations should distinguish these costs from the cost of the comparisons performed during execution.

\paragraph{Open mathematical questions}
Three questions would help to distinguish these approaches.
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{Sufficient descriptions.} For families of composable transports, how does the minimum storage needed to predict specified loop observables grow with the number of shared interfaces at fixed precision? Which relative data can be discarded?
  \item \emph{Uniform evidence.} Given a family of individually certified components, under what restrictions on effects and substitution can a single certificate over their common interface be constructed with polynomial overhead? What changes when the certificate must survive subsequent extensions of that interface?
  \item \emph{Joint realization.} Can one exhibit a language fragment with independently motivated expressive, verification, and resource requirements for which each pair has an explicit implementation, yet every implementation satisfying the first two exceeds the third? Does the obstruction survive sharing and reuse of evidence?
\end{enumerate}

\medskip
\paragraph{Closing remarks on the EVT Hypothesis}
The EVT Hypothesis admits investigation at several levels of mathematical generality. Restricted finite-state, non-von Neumann, and geometric computational models provide natural settings in which particular tradeoffs may be established rigorously. Extending these investigations to general-purpose computational architectures and the landscape of programming languages presents a substantially more difficult undertaking, requiring contributions from theoretical computer science, mathematics, and human--computer interaction.

The ultimate ambition, however, is considerably broader: to determine whether the apparent diversity of computational tradeoffs reflects a common structural principle governing computation independently of its physical realization. Whether such a principle admits a unified mathematical formulation, categorical or otherwise, remains open.

\section*{Declarations}

\paragraph{Funding}
No external funding was received for this work.

\paragraph{Competing interests}
The author declares no competing interests.

\paragraph{Data availability}
No datasets are associated with this manuscript.

\paragraph{Use of artificial intelligence}
OpenAI ChatGPT was used as a writing and research assistant during manuscript
development, including assistance with mathematical formulation and exposition,
editorial revision, and LaTeX preparation. The author assumes responsibility
for the final content, mathematical claims, and conclusions.

\bibliographystyle{alpha}
\bibliography{references}
\end{document}